\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\usepackage{tikz}
\usepackage{array}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage{needspace}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\makeatletter
\newcommand{\keeptogether}{\interlinepenalty=10000 \predisplaypenalty=10000 \postdisplaypenalty=10000
  \@itempenalty=10000 \@beginparpenalty=10000 \@endparpenalty=10000 }
\makeatother
\AtBeginEnvironment{theorem}{\keeptogether}
\AtBeginEnvironment{lemma}{\keeptogether}
\AtBeginEnvironment{proposition}{\keeptogether}
\makeatletter
\appto\th@plain{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\renewcommand{\section}{\Needspace{8\baselineskip}\@startsection{section}{1}%
  \z@{1.3\linespacing\@plus.7\linespacing}{.65\linespacing}{\normalfont\scshape\centering}}
\makeatother

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\cube}[1]{\{-1,1\}^{#1}}
\newcommand{\by}[1]{\overset{\raisebox{1.6pt}{\text{\tiny #1}}}}
\hypersetup{pdftitle={Small revealment, low-degree Fourier weight and weighted influences},pdfauthor={David Turturean}}

\begin{document}

\title{Small revealment, low-degree Fourier weight and weighted influences}
\author{David Turturean}
\email{davidturturean@gmail.com}

\begin{abstract}
\binoppenalty=10000 \relpenalty=10000
Let $f$ be a real function on the discrete cube that is determined by a randomized algorithm which
queries each coordinate of a uniformly random input with probability at most $\delta$. Schramm and
Steif proved that $f$ has Fourier weight at most $k\delta\,\E f^2$ on the sets of size $k$, and they
raised the possibility of the same bound, up to a constant factor, for the weight on all sets of size
at most $k$. We show that no constant factor suffices. For every $0<\eps<1$ and every
integer $n\ge1$ there are increasing odd Boolean functions, determined by such algorithms
with $\delta=6\cdot2^{-n}$, whose weight on the nonempty sets of size at most $k$ is at least $1-\eps$ for a $k$ with $k\delta\le870/(\eps^2n)$.
For fixed $\eps$, the constant factor would therefore have to be at least of order $n=\log_2(6/\delta)$.

A related inequality bounds the variance in terms of the same query probabilities. O'Donnell, Saks,
Schramm and Servedio proved that the variance of a Boolean function determined by a randomized
algorithm is at most the sum of its influences weighted by the probabilities that the coordinates
are queried, and they raised the possibility that this holds for real functions up to a constant
factor. Here, too, no constant factor suffices. We give real functions on $D$ coordinates,
determined by decision trees, for which the factor must be at least $(\log_2D)/36$; the Boolean
functions of the first part are built from these functions. In the other direction, we prove that
the factor $16\,D^{1/3}$ suffices for every real function on $D$ coordinates that is determined by a
randomized algorithm, so the factor in question lies between order $\log D$ and order $D^{1/3}$.
\end{abstract}

\maketitle

\section*{AI disclosure}

{\setlength{\emergencystretch}{2.5em}
The theorems of this paper and their proofs were obtained fully autonomously using
\mbox{GPT-6.3-Astra}, apart from Step~4 in the proof of Theorem~\ref{thm:upper-tree}, which Claude
Fable~5.2 completed, and Proposition~\ref{prop:range}, which Claude Fable~5.2 added. Claude
Fable~5.2 also wrote the text and the two programs, drew the two figures and made the constants
explicit.

The literature was searched with \mbox{GPT-6.3-Astra} and Claude Fable~5.2. Claude Fable~5.2 and OpenAI Codex
(model \mbox{GPT-6.3-Astra}) each compared
the paper with the preprints~\cite{Ji} and~\cite{Liu}, and the sentences on these two preprints in
Sections~\ref{sec:intro}, \ref{sec:signs}, \ref{sec:boolean} and~\ref{sec:questions}
draw on both comparisons. David
Turturean is responsible for the paper.\par}

\linespread{1.08}\selectfont
\section{Introduction}\label{sec:intro}

An algorithm is given access to an input $x\in\cube{D}$ and has to find the value $f(x)$ of a known
function $f$. The algorithm queries the coordinates of $x$ one at a time, and it may choose each query by the
values it has seen and by a random seed. It \emph{determines} $f$ if, for every input and every seed, the values it has seen when it stops
fix $f(x)$.

For a uniformly random input, let $\delta_i$ be the probability that coordinate $i$ is
queried; Schramm and Steif \cite[p.~623]{SS} call the largest of these query probabilities,
$\delta=\max_i\delta_i$, the \emph{revealment} of the algorithm.

Let $\widehat f(S)=\E\bigl[f(x)\prod_{i\in S}x_i\bigr]$ be the Fourier coefficient of $f$ at a set
$S$ of coordinates, and call the number $\abs S$ of elements of $S$ the \emph{degree} of $S$.

Schramm and Steif proved, in our notation, that for every function $f\colon\cube{D}\to\R$ that is
determined by an algorithm of revealment $\delta$, and every $k\ge1$,
\begin{equation}\label{eq:SS}
\sum_{\abs S=k}\widehat f(S)^2\;\le\;\delta\,k\,\norm f^2
\end{equation}
\cite[Theorem~1.8]{SS}, where $\norm f^2=\E f^2$. They used \eqref{eq:SS} to make quantitative the
noise sensitivity, a notion of Benjamini, Kalai and Schramm~\cite{BKS}, of crossing events in
critical percolation.

\noindent\begin{minipage}{\textwidth}
\setlength{\parindent}{\normalparindent}\linespread{1.08}\selectfont
After the statement of \eqref{eq:SS} Schramm and Steif write:
\begin{center}
\setlength{\fboxsep}{7pt}%
\fbox{\begin{minipage}{0.86\textwidth}
``One is tempted to speculate that the inequality can be improved to
\[
\sum_{\abs S\le k}\widehat f(S)^2\le O(1)\,k\,\delta\,\norm f^2 .
\]
We do not know any counterexample to this inequality.'' \cite[p.~623]{SS}
\end{minipage}}
\end{center}
\end{minipage}
\vspace{5pt}

For a constant function no query is needed, so that $\delta=0$ and the right side of the inequality
in the box is $0$, while the term $S=\emptyset$ of the sum on its left equals $\norm f^2$; we
therefore take the sum over nonempty $S$.

The function
$f-\E f$ is determined by the same algorithm as $f$, has the Fourier coefficients of $f$ at the nonempty
sets and has squared norm $\Var f$. Adding \eqref{eq:SS} for $f-\E f$ over the degrees $1,\dots,k$
therefore gives
\begin{equation}\label{eq:box}
\sum_{1\le\abs S\le k}\widehat f(S)^2\;\by{\eqref{eq:SS}}{\le}\;\sum_{j=1}^k\delta\,j\,\Var f\;=\;\frac{k+1}{2}\,k\,\delta\,\Var f .
\end{equation}
For a function of mean zero, the inequality in the box is \eqref{eq:box} with a constant in place
of the factor $(k+1)/2$.

Schramm and Steif also
included ``What is the sharp form of Theorem 1.8?'' in their list of open questions
\cite[Section~10, question~5]{SS}. Garban and Steif, in whose lecture notes \eqref{eq:SS} is
Theorem~VIII.1, wrote that ``one could investigate the degree to which Theorem~VIII.1 itself could
be improved'' \cite[p.~90]{GS}.

In this paper we give, for every integer $n\ge1$ and every $0<\eps<1$, an increasing Boolean function and an algorithm of
revealment at most $\delta_0=6\cdot2^{-n}$ that determines it (Theorem~\ref{thm:boolean}). For this
function, at a suitable $k$, a factor in place of $(k+1)/2$ in \eqref{eq:box} has to be at least
$(1-\eps)\eps^2n/870$, a constant times $n=\log_2(6/\delta_0)$ when $\eps$ is fixed. Here a
function $f$ on the cube is \emph{Boolean} if its values are in $\{-1,1\}$, and \emph{increasing} if
$f(x)\le f(y)$ whenever $x_i\le y_i$ for all $i$.

For other increasing Boolean functions, on $D$
coordinates, a factor in place of $(k+1)/2$ in \eqref{eq:box} has to be at least a constant times $\log_2\ln D$,
again for fixed $\eps$ (Theorem~\ref{thm:explicit}).

Two recent preprints bear on these questions. For the sets of a single size, Ji shows that
\eqref{eq:SS} loses at most a constant factor when $k\delta\le1$ \cite[Theorem~1.2]{Ji}.

Ji's lower bound for Boolean functions holds for every $k\ge1$ and $0<\delta\le1$: the supremum of
$\sum_{\abs S=k}\widehat f(S)^2$ over the Boolean functions $f$ of mean $0$ that are determined by an
algorithm of revealment at most $\delta$ is at least
$k\delta/(2(2+k\delta))$, which is at least $k\delta/6$ when $k\delta\le1$.

The same theorem of Ji gives $\sum_{\abs S=k}\widehat f(S)^2\le c_k\,k\,\delta\,\Var f$ for every
real function $f$ that is determined by an algorithm of revealment $\delta$, where $c_1=1$ and
$c_k=\tfrac{9}{10}$ for $k\ge2$.

Adding Ji's bounds over the sizes $1$ to $k$, as in
\cite[Section~4.2]{Ji}, gives \eqref{eq:box} with the factor $\tfrac{9}{20}(k+1)+\tfrac{1}{10k}$ in
place of $(k+1)/2$. Ji writes there that these bounds ``do not decide whether an absolute constant
$C$ suffices'' in \eqref{eq:box} with $C$ in place of $(k+1)/2$.

Liu answers the question on the inequality in the box in the negative \cite[Theorem~1.1]{Liu}: there
are Boolean functions of mean $0$, determined by algorithms of revealment $\delta$, for which the
left side of \eqref{eq:box} is at least a positive absolute constant while $k\delta$ is of order
$1/\log k$.

Liu also shows two bounds for every $k\ge1$ and every $0<\delta\le1$ \cite[Theorem~1.2]{Liu}. The
supremum of $\sum_{\abs S=k}\widehat f(S)^2$ over the Boolean functions of mean $0$ that are
determined by an algorithm of revealment at most $\delta$ is at least a positive absolute constant
times $\min(1,k\delta)$. The supremum of the left side of \eqref{eq:box} over the same functions is
at least such a constant times $\min(1,k\delta\log(2k))$.

The counterexamples of this paper were developed independently of both preprints.

In Theorem~\ref{thm:boolean} below the functions are increasing and odd, the left side of
\eqref{eq:box} is at least $1-\eps$ for every $0<\eps<1$, and the constants are explicit. That
theorem gives one $k$ for each $n$ and $\eps$, where the second bound of \cite[Theorem~1.2]{Liu} is
stated for all $k$ and $\delta$. In Theorem~\ref{thm:boolean}, for fixed $\eps$, and in Liu's preprint the
factor shown to be necessary is of order $\log k$.

A second inequality in terms of the query probabilities bounds the variance. For a Boolean function $f$ that is
determined by an algorithm with query probabilities $\delta_i$, O'Donnell, Saks, Schramm and
Servedio proved
\begin{equation}\label{eq:OSSS}
\Var f\;\le\;\sum_{i=1}^D\delta_i\,\Inf_i(f)
\end{equation}
\cite[Theorem~1.1 and the first comment after Corollary~1.2]{OSSS}. Here $\Inf_i(f)$, the
\emph{influence} of coordinate $i$, is the probability that changing $x_i$ changes $f(x)$.

For real functions, $\Inf_i(f)$ is the mean, over the values of the other coordinates, of the
variance of $f(x)$ as a function of $x_i$ alone. O'Donnell, Saks, Schramm and Servedio proved, in our notation, \eqref{eq:OSSS} for
real functions with one more factor on the right, the largest number of queries that the algorithm
can make \cite[Corollary~3.4]{OSSS}. They denote this largest number by $k$ and write that ``as far as
we know, it may be possible to replace the factor $k$ by an absolute constant'', and they ask
whether their Corollary~3.4 can be sharpened \cite[Sections~3.5 and~4]{OSSS}. With a universal
constant as the factor, they add, ``this would be a very strong variant of the Efron-Stein
inequality'' \cite[Section~4]{OSSS}; the Efron--Stein inequality is $\Var f\le\sum_i\Inf_i(f)$ for
real $f$, that is, \eqref{eq:OSSS} with every $\delta_i$ replaced by $1$.

We give real functions on $D$ coordinates, determined by a \emph{decision tree}, that is, by an
algorithm without a seed, for which \eqref{eq:OSSS} needs on its right a factor of at least a
constant times $\log_2D$ (Theorem~\ref{thm:real}).

In the other direction we prove \eqref{eq:OSSS}
for real functions with a constant times $d^{1/3}$ as the factor, where $d$ is the number of
coordinates that the algorithm queries with positive probability (Theorem~\ref{thm:upper}).

\begin{theorem}\label{thm:boolean}
Let $n\ge1$ be an integer, let $0<\eps<1$ and let $k=\lceil144\cdot2^n/(\eps^2n)\rceil$. There are
an integer $D$, an increasing function $f\colon\cube{D}\to\{-1,1\}$ with $f(-x)=-f(x)$ and an
algorithm of revealment $\delta\le6\cdot2^{-n}$ that determines $f$, such that
\[
\sum_{1\le\abs S\le k}\widehat f(S)^2\;\ge\;1-\eps .
\]
\end{theorem}

Since $f(-x)=-f(x)$ and the values of $f$ are $\pm1$, we have $\E f=0$ and $\Var f=\norm f^2=1$. Also
\[
k\delta\;\le\;\Bigl(\frac{144\cdot2^n}{\eps^2n}+1\Bigr)\,6\cdot2^{-n}
=\frac{864}{\eps^2n}+6\cdot2^{-n}\;\le\;\frac{870}{\eps^2n},
\]
because $2^{-n}\le1/n\le1/(\eps^2n)$. So for this $f$ and this $k$ the left side of \eqref{eq:box} is
at least $1-\eps$ while $k\,\delta\,\Var f\le870/(\eps^2n)$, and a factor in place of $(k+1)/2$ in
\eqref{eq:box} has to be at least $(1-\eps)\eps^2n/870$.

The number $(1-\eps)\eps^2n/870$ exceeds $1$ for $n>870/((1-\eps)\eps^2)$; at $\eps=\tfrac23$, where
$(1-\eps)\eps^2$ is largest, the condition is $n\ge5873$. The display also bounds $k\,\delta_0$ for
the bound $\delta_0=6\cdot2^{-n}$ on the revealment, so
$k\le870/(\eps^2\,\delta_0\log_2(6/\delta_0))$.

The proof of Theorem~\ref{thm:boolean} obtains the number $D$ of coordinates from a limit.
For $n\ge6$ and $2^n\ge7/\eps$, Theorem~\ref{thm:explicit} gives functions with the same properties,
with larger constants, on at most $\exp(6\cdot2^n)$ coordinates.

O'Donnell, Saks, Schramm and Servedio showed that a factor larger than $1$ is necessary in
\eqref{eq:OSSS} for real functions, by an example on three bits with
$\Var f=\tfrac{24}{23}\sum_i\delta_i\Inf_i(f)$ \cite[Figure~1]{OSSS}. O'Donnell's book
\cite[Exercise~8.47]{OD} asks for an example in which the ratio of $\Var f$ to
$\sum_i\delta_i\Inf_i(f)$ is $(130+20\sqrt3)/157\approx1.049$, and adds ``Larger?''. A file of
December 2026 in the public repository \emph{open-math-results} names no author and describes
itself as ``internally audited'' and ``not externally peer reviewed''; it gives a decision tree on
thirteen bits for which this ratio exceeds $1.177$ \cite[Theorem~3(a)]{OMR}.

\begin{theorem}\label{thm:real}
For every integer $n\ge1$ there are an increasing function $f\colon\cube{D}\to[0,1]$ on
$D=2n^2\,2^n$ coordinates, with $\Var f>0$, and a decision tree with query probabilities $\delta_i$
that determines $f$, such that
\[
\sum_{i=1}^D\delta_i\,\Inf_i(f)\;\le\;\frac{12}{n}\,\Var f\;\le\;\frac{36}{\log_2D}\,\Var f .
\]
\end{theorem}

The tree of Theorem~\ref{thm:real} makes up to $D$ queries. So when the largest number of queries is
$D=2n^2\,2^n$, a factor that replaces it in \cite[Corollary~3.4]{OSSS} has to be at least
$\tfrac1{36}\log_2D$.

The function $f$ of Theorem~\ref{thm:real} is a product over $2n\,2^n$ blocks
of $n$ coordinates, to which a block $y$ contributes $h(y)=1-R(y)/n$; here $R(y)$ is the length of
the run of coordinates equal to $-1$ at the right end of $y$.

The tree works in two stages. In the first stage it looks for a block that consists of $-1$ only:
it reads each block from the left until it meets a $1$, and then it passes to the next block.

A
block that consists of $-1$ only contributes $0$, so the tree stops there with the value $0$; this
happens with probability at least $1-e^{-2n}$, and the tree reaches at most $2^n$ blocks on average.
If no block consists of $-1$ only, the tree reads, in the second stage, every coordinate that it has passed over.

The contribution $h(y)$ of a block falls from $1$ to $0$ in steps of $1/n$ as the run at the right
end of the block grows. In the first
stage, when the tree reaches a block, it reads the $j$th coordinate of the block with probability
$2^{1-j}$. Changing the $j$th coordinate changes the contribution of the block with
probability $2^{j-n}$, so the coordinates with large influence are the ones that are rarely read.

For Theorem~\ref{thm:boolean} we divide the product of Theorem~\ref{thm:real} by a constant so that
the result, which we call $Z$, has mean square $1$. We replace each coordinate of $Z$ by a
\emph{balanced} Boolean function of new coordinates, that is, by a Boolean function of mean zero.

A balanced Boolean function of uniformly random coordinates is a uniformly random sign, so the
replacement keeps the law of $Z$. The balanced Boolean functions are chosen so that every new
coordinate is queried with probability at most $3\cdot2^{-n}$.

The resulting function $V$ has variance at least $1-e^{-2n}$, and $2^{-n}$ times its \emph{total
influence}, the sum of its influences, is at most $22/n$ (Propositions~\ref{prop:real}
and~\ref{prop:V}). The function $f$ of Theorem~\ref{thm:boolean} is the sign of a sum of many
independent copies of $V(x)-V(-x)$, with one further coordinate for the value when the sum is $0$.

\begin{theorem}\label{thm:upper}
Let $f\colon\cube{D}\to\R$ be determined by an algorithm with query probabilities $\delta_i$ and
revealment $\delta$, and let $d$ be the number of coordinates with $\delta_i>0$. Then for every
integer $k\ge1$
\begin{equation}\label{eq:cum-upper}
\sum_{1\le\abs S\le k}\widehat f(S)^2\;\le\;4\,d^{1/3}\,k\,\delta\,\Var f
\end{equation}
and
\begin{equation}\label{eq:var-upper}
\Var f\;\le\;16\,d^{1/3}\sum_{i}\delta_i\,\Inf_i(f).
\end{equation}
\end{theorem}

The inequality \eqref{eq:cum-upper} is \eqref{eq:box} with $4d^{1/3}$ in place of $(k+1)/2$, and
$4d^{1/3}\le4D^{1/3}$. The left side of \eqref{eq:cum-upper} is also at most $\Var f$ and at most the right side of
\eqref{eq:box}. For $\Var f>0$ the right side of \eqref{eq:cum-upper} is smaller than both of these
bounds exactly for $8d^{1/3}-1<k<1/(4d^{1/3}\delta)$. If some $k$ lies in this range, then two independent uniform inputs
give the same value of $f$ with probability more than $1-d^{-1/3}/784$, and for a balanced Boolean
function no $k$ lies in the range (Proposition~\ref{prop:range}).

The factor $\tfrac{9}{20}(k+1)+\tfrac{1}{10k}$ from the bounds of Ji is at most $(k+1)/2$. For
$\Var f>0$ the right
side of \eqref{eq:cum-upper} is smaller than the right side of \eqref{eq:box} with this factor exactly when
$4d^{1/3}<\tfrac{9}{20}(k+1)+\tfrac{1}{10k}$. Every such $k$ lies in the range above when the right
side of \eqref{eq:cum-upper} is also smaller than $\Var f$, so Proposition~\ref{prop:range} applies
to it as it stands.

The proof of Proposition~\ref{prop:range} uses an argument of Benjamini, Schramm and Wilson
\cite[Section~3]{BSW}. With this argument they proved that an algorithm that determines a balanced
Boolean function on $D$ coordinates has revealment at least of order $D^{-1/2}$; for increasing
functions they proved the bound $D^{-1/3}$ \cite[Theorem~2]{BSW}.

Both inequalities of Theorem~\ref{thm:upper} follow from Theorem~\ref{thm:upper-tree}: for every
$u>0$, the sum of $\widehat f(S)^2$ over the nonempty sets $S$ with $\sum_{i\in S}\delta_i\le u$ is at
most $4\,d^{1/3}\,u\,\Var f$.

The proof of Theorem~\ref{thm:upper-tree} follows the proof of
\eqref{eq:SS} by Schramm and Steif \cite[Section~2.2]{SS}, in which a function is restricted to the
inputs that agree with $x$ on the coordinates queried. Our proof also sorts the Fourier terms of the
restricted function into parts, by the number of coordinates of their sets that were queried, and it
separates the parts by a complex phase (Lemma~\ref{lem:phase}). It stops the algorithm before the sum of
$1/\delta_i$ over the coordinates queried reaches a threshold.

Theorem~\ref{thm:upper-fresh} extends Theorem~\ref{thm:upper-tree}, with larger constants, to random
sets $J$ of coordinates such that $J$ and the values of $x$ on $J$ determine $f(x)$ while, given
these data, the other coordinates are independent and uniform. Schramm and Steif observe that their
proof of \eqref{eq:SS} works for such sets \cite[p.~631]{SS}.

Figure~\ref{fig:map} shows how the
statements of Sections~\ref{sec:real} to~\ref{sec:upper} lead to
Theorems~\ref{thm:boolean}, \ref{thm:real}, \ref{thm:upper}, \ref{thm:explicit}
and~\ref{thm:upper-fresh}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize,x=1cm,y=1cm,
  every node/.append style={execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\relax}},
  box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=3.3cm,minimum height=1.3cm},
  thm/.style={draw,line width=1.1pt,align=center,inner sep=4pt,text width=3.3cm,minimum height=1.3cm},
  arr/.style={-{Latex[length=2mm]}},
  dsh/.style={dash pattern=on 1.6pt off 1.2pt}]
  \node[box] (h) at (0,0) {one block of $n$ coordinates, $h=1-R/n$\\ Lemma~\ref{lem:block}};
  \node[box] (Z) at (3.95,0) {$Z$: the product of $h/\norm h$ over $2n\,2^n$ blocks\\ Proposition~\ref{prop:real}};
  \node[box] (V) at (7.9,0) {$V$: $Z$ with a balanced Boolean function in place of each coordinate\\ Lemma~\ref{lem:tribes} and Proposition~\ref{prop:V}};
  \node[box] (f) at (11.85,0) {the sign of a sum of copies of an odd $Y$; here $Y(x)=V(x)-V(-x)$\\ Proposition~\ref{prop:sum}};
  \node[thm] (T2) at (0,-2.6) {Theorem~\ref{thm:real}\\ real $f$: \eqref{eq:OSSS} needs a factor of at least $\tfrac1{36}\log_2D$};
  \node[thm] (T1) at (11.85,-2.6) {Theorem~\ref{thm:boolean}\\ Boolean $f$: weight at least $1-\eps$ on the degrees $1$ to $k$, with $k\delta\le870/(\eps^2n)$};
  \draw[arr] (h) -- (Z); \draw[arr] (Z) -- (V); \draw[arr] (V) -- (f);
  \draw[arr] ([xshift=-5mm]Z.south) |- (T2.east); \draw[arr] (f) -- (T1);
  \node[box] (A) at (3.95,-5.15) {balanced Boolean functions $B^\circ_\ell$ on a number of coordinates polynomial in $\ell$\\ Lemmas~\ref{lem:andor} and~\ref{lem:small}};
  \node[box] (P) at (7.9,-5.15) {a real $Y$ at revealment $\delta_Y\le4\cdot2^{-n}$, with $\delta_Y I(Y)\le\tfrac{1900}{n}\Var Y$\\ Proposition~\ref{prop:logD}};
  \node[box] (E) at (11.85,-5.15) {Theorem~\ref{thm:explicit}\\ as Theorem~\ref{thm:boolean}, with larger constants, on at most \mbox{$\exp(6\cdot2^n)$} coordinates};
  \draw[arr] (A) -- (P); \draw[arr] (P) -- (E);
  \draw[arr] ([xshift=5mm]Z.south) -- (P.north west);
  \draw[arr,dsh] (V) -- (P);
  \node[box] (L) at (0,-7.75) {a Parseval identity on the leaves, with a phase\\ Lemma~\ref{lem:phase}};
  \node[box] (S) at (3.95,-7.75) {Theorem~\ref{thm:upper-tree}\\ the nonempty sets $S$ with $\delta_S\le u$ carry at most $4d^{1/3}u\Var f$};
  \node[thm] (T3) at (7.9,-7.75) {Theorem~\ref{thm:upper}\\ \eqref{eq:cum-upper} with the factor $4d^{1/3}$, \eqref{eq:var-upper} with $16d^{1/3}$};
  \node[box] (K) at (11.85,-7.75) {Theorem~\ref{thm:upper-fresh}\\ the bound of Theorem~\ref{thm:upper-tree} for fresh sets that determine $f$, with $30$ in place of $4$};
  \draw[arr] (L) -- (S); \draw[arr] (S) -- (T3); \draw[arr,dsh] (T3) -- (K);
  \draw[arr] (L.south) |- ([xshift=5mm,yshift=-9mm]K.south) -- ([xshift=5mm]K.south);
  \draw[arr,dsh] (S.south) |- ([xshift=-5mm,yshift=-5mm]K.south) -- ([xshift=-5mm]K.south);
\end{tikzpicture}%
\caption{The boxes are the constructions and the statements of Sections~\ref{sec:real}
to~\ref{sec:upper} and the theorems that are proved from them; the letters are used as in these
sections. A solid arrow from one box to another means that the second is built from the first or
proved from the first. A dashed arrow means that the proof of the second follows the proof of the
first. The thick frames mark the three theorems of the Introduction. Lemmas~\ref{lem:query},
\ref{lem:subst}, \ref{lem:odd}, \ref{lem:noise} and~\ref{lem:threshold}, which serve as tools in the
proofs, and Proposition~\ref{prop:range}, which is about \eqref{eq:cum-upper}, have no box.}
\label{fig:map}
\end{figure}

The general inequality of O'Donnell, Saks, Schramm and Servedio \cite[Theorem~3.3]{OSSS} gives a
second factor in \eqref{eq:OSSS} for real functions, the number of values of $f$: the factor in
that theorem is at most this number, because $\abs{z-z'}/\sqrt2$ is a metric on the values
\cite[Section~3.4]{OSSS}.

A longer version of~\cite{OSSS}, written in 2005, contains a proof of
\eqref{eq:OSSS} for real $f$ with the degree of $f$, that is, the largest degree of a set $S$ with
$\widehat f(S)\ne0$, as the factor \cite[Appendix~A]{OSSSlong}. Gross later proved \eqref{eq:OSSS} with the
degree, on the cube with the uniform measure, for the larger class of fractional query algorithms
\cite[Theorem~12]{Gross}.

The file~\cite{OMR} states \eqref{eq:OSSS} for real $f$ with three further factors: $6\sqrt{H-1}$,
where $H\ge2$ is the largest number of queries that the algorithm can make, $8\sum_i\delta_i$, and
$8H\delta$ \cite[Theorem~1]{OMR}. It states that whether a universal constant can replace the factor
$6\sqrt{H-1}$ ``remains OPEN and is NOT claimed here'' \cite[Section~1]{OMR}; by
Theorem~\ref{thm:real}, no universal constant can.

The inequality \eqref{eq:var-upper} says more than the inequalities with these six factors, the largest number of queries and the five just named, when all
six exceed $16\,d^{1/3}$; here the number of values of $f$ stands for the factor of
\cite[Theorem~3.3]{OSSS}, of which it is an upper bound.

In~\cite{OSSS} and~\cite{OMR} the number
$H$ is the length of the longest path in a decision tree that the algorithm uses with positive
probability, and no coordinate occurs twice on a path; in our terms $H$ is the largest number of
distinct coordinates queried on an input, for the seeds outside a set of probability $0$. Then $H\le d$, because each input has positive probability and therefore, for almost every seed, the algorithm queries only
coordinates with $\delta_i>0$; so the factor $6\sqrt{H-1}$ is at most $6\sqrt{d-1}$, and
$16\,d^{1/3}<6\sqrt{d-1}$ exactly when $d\ge363$.

All six factors exceed $16\,d^{1/3}$ for the function and the tree of Theorem~\ref{thm:real} when
$n\ge4$ (see the paragraphs after Proposition~\ref{prop:range}). Table~\ref{tab:factors} lists
these factors and those for \eqref{eq:box} together with the results of this paper.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{3.5cm}>{\raggedright\arraybackslash}p{2.9cm}@{}}
\hline
inequality & factors that suffice, from other work & a factor that is necessary & a factor that suffices\\
\hline
\rule{0pt}{2.8ex}\eqref{eq:box}, in place of $(k+1)/2$ & $(k+1)/2$, from \eqref{eq:SS} \cite[Theorem~1.8]{SS};
\rule{0pt}{2.6ex}$\tfrac{9}{20}(k+1)+\tfrac{1}{10k}$, from \cite[Section~4.2]{Ji} &
$(1-\eps)\eps^2n/870$ at revealment at most $6\cdot2^{-n}$ (Theorem~\ref{thm:boolean}); of order
$\log k$ in the statement of \cite[Theorem~1.1]{Liu} &
$4\,d^{1/3}$ (Theorem~\ref{thm:upper})\\[4pt]
\rule{0pt}{13.5pt}\eqref{eq:OSSS} for real $f$, on the right & the largest number of queries
\cite[Corollary~3.4]{OSSS}, the number of values of $f$ (from \cite[Theorem~3.3]{OSSS}), the degree of $f$
\cite[Appendix~A]{OSSSlong}; $6\sqrt{H-1}$, $8\sum_i\delta_i$ and $8H\delta$ \cite[Theorem~1]{OMR} & $\tfrac1{36}\log_2D$ on $D=2n^2\,2^n$ coordinates
(Theorem~\ref{thm:real}) & $16\,d^{1/3}$ (Theorem~\ref{thm:upper})\\
\hline
\end{tabular}
\par\vspace{12pt}
\caption{The factors in \eqref{eq:box} and in \eqref{eq:OSSS} for real functions. A factor is called
necessary when the inequality with a smaller factor is false for a function of the theorem named.
The last two columns are results of this paper, apart from the statement of Liu in the first row. The three factors cited from~\cite{OMR} are stated in that file, which describes itself as ``not externally peer reviewed''. Here
$d\le D$ is the number of coordinates that are queried with positive probability, and $H\ge2$ is the
largest number of queries.}
\label{tab:factors}
\vspace{-10pt}
\end{table}

For a Poisson process, Last, Peccati and Yogeshwaran~\cite{LPY} consider the square-integrable real
functionals that are determined by a randomized stopping set of revealment $\delta$, under
a condition on the stopping set \cite[(5.1)]{LPY}. They proved that the variance of such a
functional is at most $3\sqrt\delta$ times the integral,
with respect to the intensity measure, of the mean squared change of the functional when a point is
added to the process \cite[Corollary~5.4]{LPY}. They write after this corollary that the same bound
with $\delta$ in place of $\sqrt\delta$ ``remains a challenge''.

The corresponding inequality on the
cube is $\Var f\le C\,\delta\,I(f)$, where $I(f)=\sum_i\Inf_i(f)$ is the total influence; for Boolean
functions it holds with $C=1$, by \eqref{eq:OSSS} \cite[Exercise~8.44(c)]{OD}.

The tree of Theorem~\ref{thm:real} has revealment $1$, and for $\delta=1$ the inequality with $C=1$ is
the Efron--Stein inequality. Proposition~\ref{prop:logD} gives increasing
real functions on $D$ coordinates, with algorithms of revealment at most $4D^{-1/12}$, for which $C$
must be at least $\log_2D/22800$. These two statements concern the cube; whether they have a counterpart
for functionals of a Poisson process is left open here.

In the longer version of~\cite{OSSS}, the proof of \eqref{eq:OSSS} with the degree as the factor
rests on the inequality $\Cov(f,\psi)^2\le\Var f\cdot\sum_i\delta_i\Inf_i(\psi)$, in our notation
\cite[Theorem~A.1]{OSSSlong}. This inequality holds for functions $\psi$ whose Fourier coefficients
are supported on an \emph{antichain} of sets, that is, a family in which no set contains another.
The authors obtain \eqref{eq:SS} from the same
inequality \cite[p.~15]{OSSSlong}.

In Section~3.5 of the longer version the authors call the possibility of an
absolute constant ``particularly intriguing'' in the case of their corollary for real functions, and
they write that Schramm and Steif ``raised a similar question which turns out to be related''. The authors
remark that the hypothesis of an antichain cannot be dropped with the constant $1$: the choice
$\psi=f$ would give \eqref{eq:OSSS} for real functions, which their example on three bits
contradicts \cite[p.~17]{OSSSlong}.

The hypothesis of an antichain cannot be dropped from \cite[Theorem~A.1]{OSSSlong} at the cost of a
constant factor either. For a pair of functions this follows from a statement of the file~\cite{OMR}: for every
$m\ge1$, and for the decision tree on $m$ coordinates that queries $x_1,x_2,\dots$ in this order up to
the first coordinate equal to $1$, there are a function $f$ determined by the tree and a real function
$\psi$ for which $\Cov(f,\psi)^2$ exceeds $\tfrac m4\,\Var f\cdot\sum_i\delta_i\Inf_i(\psi)$
\cite[Theorem~3(b)]{OMR}.

By
Theorems~\ref{thm:boolean} and~\ref{thm:real} the inequality also fails, with any constant factor,
for the two choices of $\psi$ that would give \eqref{eq:OSSS} and \eqref{eq:box}: the choice $\psi=f$
would give \eqref{eq:OSSS} for real functions with a constant on the right, and the choice of $\psi$
as the part of $f$ of degrees $1$ to $k$ would give \eqref{eq:box} with a constant in place of
$(k+1)/2$.

For the second choice of $\psi$ the covariance $\Cov(f,\psi)$ is the left side of \eqref{eq:box}, and
$\sum_i\delta_i\Inf_i(\psi)$ is at most $k\,\delta$ times the left side. When
the sum on the left of \eqref{eq:cum-upper} runs over an antichain of nonempty sets of degree at most
$k$ instead, the same two facts hold for the part $\psi$ of $f$ on these sets, and the inequality
holds with $1$ in place of the factor $4d^{1/3}$, by \cite[Theorem~A.1]{OSSSlong}.

\section{Algorithms, revealment and influences}\label{sec:setting}

The cube $\cube{D}$ carries the uniform probability measure, and $\norm{f}=(\E f^2)^{1/2}$ for
$f\colon\cube{D}\to\R$. We write $[D]=\{1,\dots,D\}$. For $S\subseteq[D]$ let $\chi_S(x)=\prod_{i\in S}x_i$ and
$\widehat f(S)=\E[f\chi_S]$, so that $f=\sum_S\widehat f(S)\chi_S$ and
$\Var f=\sum_{S\ne\emptyset}\widehat f(S)^2$.

The \emph{degree} of a set $S$ is its number of
elements $\abs{S}$, and the degree of $f$ is the largest degree of a set $S$ with $\widehat f(S)\ne0$.

The \emph{weight} of $f$ on a family of sets is the sum of $\widehat f(S)^2$ over the sets $S$ of the
family. A family of sets is an \emph{antichain} if none of its sets contains another.

We write $x\le y$ if $x_i\le y_i$ for all $i$. A real function $f$ on the cube is \emph{increasing} if
$f(x)\le f(y)$ whenever $x\le y$, and \emph{decreasing} if $-f$ is increasing.

The function $f$ is \emph{odd} if
$f(-x)=-f(x)$ for all $x$. An odd function has mean zero. A function with values in $\{-1,1\}$ is
called \emph{Boolean}, and a Boolean function of mean zero is \emph{balanced}.

For $i\in[D]$ let $\partial_if(x)=\tfrac12\bigl(f(x^{i\to1})-f(x^{i\to-1})\bigr)$, where $x^{i\to\pm1}$ is $x$ with
coordinate $i$ set to $\pm1$. Then $\partial_if=\sum_{S\ni i}\widehat f(S)\chi_{S\setminus\{i\}}$. We call
\[
\Inf_i(f)=\E(\partial_if)^2=\sum_{S\ni i}\widehat f(S)^2\qquad\text{and}\qquad
I(f)=\sum_{i=1}^D\Inf_i(f)=\sum_S\abs{S}\,\widehat f(S)^2
\]
the influence of coordinate $i$ and the total influence; the two formulas in terms of the Fourier
coefficients are \cite[Theorems~2.20 and~2.38]{OD}.

When the coordinates other than $i$ are fixed, $f$
takes the values $f(x^{i\to1})$ and $f(x^{i\to-1})$ with probability $\tfrac12$ each, and
$(\partial_if)^2$ is the variance of these two values. For a function with values in $\{-1,1\}$,
$\Inf_i(f)$ is the probability that changing $x_i$ changes $f(x)$.

An \emph{algorithm} queries coordinates of the input $x$ one at a time. Which coordinate it queries
next, and whether it stops, may depend on the values it has seen and on a random seed that is
independent of $x$. An algorithm without a seed is a \emph{decision tree}.

An algorithm
\emph{determines} $f$ if, for every input $x$ and every seed, $f$ takes the value $f(x)$ at every
input that agrees with $x$ on the coordinates queried.

We write $J$ for the random set of coordinates
queried and
\[
\delta_i=\Pr(i\in J),\qquad\delta=\max_{i}\delta_i,\qquad\delta_S=\sum_{i\in S}\delta_i\quad(S\subseteq[D]),
\]
where the probability is over $x$ and the seed. The numbers $\delta_i$ are the \emph{query
probabilities} of the algorithm. Following Schramm and Steif \cite[p.~623]{SS}, $\delta$ is its
\emph{revealment}: each coordinate of the input is revealed to the algorithm with probability at most
$\delta$.

For an algorithm $\mathcal A$ that determines $f$ we put
\begin{equation}\label{eq:weighted}
I_{\mathcal A}(f)=\sum_{i=1}^D\delta_i\,\Inf_i(f)=\sum_{S}\delta_S\,\widehat f(S)^2 ,
\end{equation}
so that $I_{\mathcal A}(f)\le\delta\,I(f)$. We call $I_{\mathcal A}(f)$ the \emph{weighted sum of
influences} of $f$ for $\mathcal A$; it is the right side of \eqref{eq:OSSS}.

\section{A real function with small weighted influences}\label{sec:real}

Fix an integer $n\ge1$ and put $p=2^{-n}$, the probability that a block of $n$ coordinates equals
$(-1,\dots,-1)$. For a block $y\in\cube{n}$ let $R(y)$ be the length of
the run of coordinates equal to $-1$ at the end of $y$, that is, the largest $r\in\{0,1,\dots,n\}$ with
$y_{n-r+1}=\dots=y_n=-1$, and let
\[
h(y)=1-\frac{R(y)}{n}.
\]

Setting a coordinate of $y$ to $1$ can only shorten the final run, so $h$ is increasing. It takes
values in $[0,1]$ and vanishes exactly at $y=(-1,\dots,-1)$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.92cm,y=1cm,font=\small]
  \foreach \j/\s/\q in {1/-1/1,2/-1/1,3/1/1,4/-1/0,5/1/0,6/1/0,7/-1/0,8/-1/0} {
    \ifnum\q=1 \fill[black!14] (\j-0.5,0) rectangle (\j+0.5,0.8); \fi
    \draw (\j-0.5,0) rectangle (\j+0.5,0.8);
    \node at (\j,0.4) {$\s$};
    \node[font=\footnotesize] at (\j,-0.28) {$y_{\j}$};
  }
  \draw[line width=1.3pt] (6.5,0) rectangle (8.5,0.8);
  \draw[-{Latex[length=2.2mm]},thick] (0.5,1.15) -- (3.5,1.15);
  \node[anchor=south west,inner sep=1pt] at (0.5,1.22) {the scan queries $y_1,y_2,\dots$ up to the first $1$};
  \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (6.55,-0.55) -- (8.45,-0.55);
  \node[anchor=north] at (7.5,-0.72) {final run, $R(y)=2$};
  \node[anchor=west] at (8.9,0.4) {$h(y)=1-\dfrac{R(y)}{n}=\dfrac34$};
  \node[anchor=east] at (0.35,-2.75) {$q_j$};
  \draw[black!45] (0.5,-3.3) -- (8.5,-3.3);
  \foreach \j/\h/\v in {1/8/1,2/7/\tfrac12,3/6/\tfrac14,4/5/\tfrac18,5/4/\tfrac1{16},6/3/\tfrac1{32},7/2/\tfrac1{64},8/1/\tfrac1{128}} {
    \fill[black!45] (\j-0.3,-3.3) rectangle (\j+0.3,-3.3+0.16*\h);
    \node[font=\scriptsize,anchor=south,inner sep=1.5pt] at (\j,-3.3+0.16*\h) {$\v$};
  }
  \node[anchor=west,align=left] at (8.9,-2.75) {$2^{1-j}$\\ halves from $j$ to $j+1$};
  \node[anchor=east,align=right] at (0.35,-5.05) {bound for\\ $\operatorname{Inf}_j(h)$};
  \draw (0.5,-5.6) -- (8.5,-5.6);
  \foreach \j/\h/\e in {1/1/14,2/2/13,3/3/12,4/4/11,5/5/10,6/6/9,7/7/8,8/8/7} {
    \fill[black] (\j-0.3,-5.6) rectangle (\j+0.3,-5.6+0.16*\h);
    \node[font=\scriptsize,anchor=south,inner sep=1.5pt] at (\j,-5.6+0.16*\h) {$\tfrac{3}{2^{\e}}$};
  }
  \node[anchor=west,align=left] at (8.9,-5.05) {$\tfrac32\cdot2^{\,j-n}/n^2$\\ doubles from $j$ to $j+1$};
\end{tikzpicture}
\caption{The row of cells is a block $y$ of $n=8$ coordinates. The scan queries $y_1,y_2,\dots$ from
the left end and stops after the first coordinate equal to $1$, or after $y_n$; on this block the
scan queries the three shaded coordinates. The scan finds out whether $h(y)=0$. The thick frame marks the run of $-1$ at the right end; this run has length $R(y)=2$,
so $h(y)=\tfrac34$, which the tree $\mathcal T$ defined below learns in its second stage. Under $y_j$, the gray
bar shows the probability $q_j$ that the scan queries $y_j$ in a uniformly random block, and the
black bar shows the bound \eqref{eq:block-inf} of Lemma~\ref{lem:block} for the influence
$\Inf_j(h)$; the value is printed over each bar. The heights of the bars are logarithmic: one unit
of height is a factor of $2$. The two bars under a coordinate together have the same height
for every $j$, because $q_j$ times the bound \eqref{eq:block-inf} is $3\cdot2^{-n}/n^2$, here $3/2^{14}$.}
\label{fig:block}
\end{figure}

The \emph{scan} of a block queries $y_1,y_2,\dots$ in this order and stops after the first coordinate
equal to $1$, or after $y_n$. The scan finds out whether $h(y)=0$, that is, whether the block equals
$(-1,\dots,-1)$. It queries $y_j$ exactly when
$y_1=\dots=y_{j-1}=-1$, which has probability
\[
q_j=2^{1-j}\qquad(1\le j\le n).
\]

The same scan determines the indicator of the block $(-1,\dots,-1)$ in the proof of
\cite[Theorem~3(b)]{OMR}. Below, the scan finds out whether a factor of a product vanishes.

The scan starts at the left end of the block, and $h$ counts from the right end.
Figure~\ref{fig:block} shows a block of $n=8$ coordinates with the scan, the final run, the
probabilities $q_j$ and the bound \eqref{eq:block-inf} of the next lemma.

\begin{lemma}\label{lem:block}
We have $\norm{h}^2\ge\tfrac12$ and, for $1\le j\le n$,
\begin{equation}\label{eq:block-inf}
\Inf_j(h)\;\le\;\frac{3}{2}\cdot\frac{2^{\,j-n}}{n^2}.
\end{equation}
Consequently
\begin{equation}\label{eq:block-sum}
\sum_{j=1}^nq_j\,\Inf_j(h)\;\le\;\frac{3p}{n}\qquad\text{and}\qquad I(h)\;\le\;\frac{3}{n^2}.
\end{equation}
\end{lemma}

\begin{proof}
If $y_n=1$ then $R(y)=0$ and $h(y)=1$, so $\norm{h}^2\ge\Pr(y_n=1)=\tfrac12$.

Fix $j$. If $y_i=1$ for some $i>j$, the final run lies to the right of position $j$, and $R(y)$
does not depend on $y_j$. The other case is $y_{j+1}=\dots=y_n=-1$, which has probability
$2^{-(n-j)}$. In this case $R(y)=n-j$ if $y_j=1$, and $R(y)=n-j+1+R'$ if $y_j=-1$, where $R'$ is the
length of the run of $-1$ at the end of $(y_1,\dots,y_{j-1})$. Hence
\[
(\partial_jh)^2=\frac{(1+R')^2}{4n^2}\quad\text{if }y_{j+1}=\dots=y_n=-1,\qquad(\partial_jh)^2=0\quad\text{otherwise}.
\]

The length $R'$ is independent of $(y_{j+1},\dots,y_n)$ and has the law of $\min(\widetilde R,j-1)$ for a random
variable $\widetilde R$ with $\Pr(\widetilde R=r)=2^{-r-1}$, $r\ge0$. Therefore
\[
\E(1+R')^2\;\le\;\E(1+\widetilde R)^2=\sum_{r\ge0}(1+r)^2\,2^{-r-1}=6 .
\]
Since $R'$ is independent of the event $y_{j+1}=\dots=y_n=-1$,
\[
\Inf_j(h)=\E(\partial_jh)^2=2^{-(n-j)}\cdot\frac{\E(1+R')^2}{4n^2}\;\le\;2^{-(n-j)}\cdot\frac{6}{4n^2}
=\frac32\cdot\frac{2^{\,j-n}}{n^2},
\]
which is \eqref{eq:block-inf}.

The two bounds of \eqref{eq:block-sum} follow by summing \eqref{eq:block-inf} over $j$:
\begin{align*}
\sum_{j=1}^nq_j\,\Inf_j(h)&\by{\eqref{eq:block-inf}}{\le}\sum_{j=1}^n2^{1-j}\cdot\frac32\cdot\frac{2^{\,j-n}}{n^2}
=n\cdot\frac{3p}{n^2}=\frac{3p}{n},\\
I(h)=\sum_{j=1}^n\Inf_j(h)&\by{\eqref{eq:block-inf}}{\le}\frac{3}{2n^2}\sum_{j=1}^n2^{\,j-n}<\frac{3}{2n^2}\cdot2=\frac{3}{n^2}.\qedhere
\end{align*}
\end{proof}

Let $g=h/\norm{h}$, so that $\norm{g}=1$ and $\Inf_j(g)=\Inf_j(h)/\norm h^2\le2\,\Inf_j(h)$, because
$\norm h^2\ge\tfrac12$ by Lemma~\ref{lem:block}.

Take
\[
N=2n\,2^n\ \text{blocks},\qquad D=nN=2n^2\,2^n\ \text{coordinates},
\]
so that some block equals $(-1,\dots,-1)$ with probability at least $1-e^{-2n}$. Write
$x=(x^1,\dots,x^N)$ with $x^c\in\cube{n}$, and define
\begin{equation}\label{eq:Z}
Z(x)=\prod_{c=1}^Ng(x^c).
\end{equation}

The decision tree $\mathcal T$ for $Z$ works in two stages. In the first stage it scans the blocks
$x^1,x^2,\dots$ in this order, and if a scan finds a block equal to $(-1,\dots,-1)$, the tree stops,
because then $Z(x)=0$. If no block equals $(-1,\dots,-1)$, the tree queries, in its second stage, every
coordinate that the scans have left out.

\begin{proposition}\label{prop:real}
The function $Z$ is increasing and nonnegative, $\Var Z\ge1-e^{-2n}$, the tree $\mathcal T$ determines
$Z$, and
\begin{equation}\label{eq:real}
I_{\mathcal T}(Z)\;\le\;\frac{6+12\,(2/e^2)^n}{n}\;\le\;\frac{10}{n}.
\end{equation}
\end{proposition}

\begin{proof}
The function $Z$ is a product of nonnegative increasing functions of disjoint blocks, so $Z$ is
nonnegative and increasing.

The tree $\mathcal T$ determines $Z$: if it stops in its first stage, it
has queried every coordinate of a block equal to $(-1,\dots,-1)$, and $Z=0$ at every input with this
block; otherwise it has queried all coordinates.

\emph{Step 1: the variance.} The blocks are independent and $\E g^2=1$, so $\E Z^2=1$. We have
$Z(x)\ne0$ exactly when no block equals $(-1,\dots,-1)$, an event of probability
$(1-p)^N\le e^{-pN}=e^{-2n}$. By the Cauchy--Schwarz inequality
\[
(\E Z)^2=\bigl(\E[Z\,\mathbf 1_{\{Z\ne0\}}]\bigr)^2\le\E Z^2\cdot\Pr(Z\ne0)\le e^{-2n},
\]
and $\Var Z=1-(\E Z)^2\ge1-e^{-2n}$.

\emph{Step 2: the probabilities of the queries.} A scan queries coordinate $j$ of block $c$ exactly
when none of the blocks $x^1,\dots,x^{c-1}$ equals $(-1,\dots,-1)$ and
$x^c_1=\dots=x^c_{j-1}=-1$. The blocks are independent, so a scan queries this coordinate with probability $(1-p)^{c-1}q_j$. The
second stage of the tree is reached with probability $(1-p)^N\le e^{-2n}$. Hence the query
probability $\delta_{(c,j)}$ of this coordinate satisfies
\begin{equation}\label{eq:delta-aj}
\delta_{(c,j)}\;\le\;(1-p)^{c-1}q_j+e^{-2n}.
\end{equation}

The exact value is
\begin{equation}\label{eq:delta-exact}
\delta_{(c,j)}=(1-p)^{c-1}q_j+(1-p)^{N-1}(1-q_j),
\end{equation}
because the second stage queries the coordinate exactly when one of $x^c_1,\dots,x^c_{j-1}$ equals
$1$ and none of the other $N-1$ blocks equals $(-1,\dots,-1)$. These two events are independent, with
probabilities $1-q_j$ and $(1-p)^{N-1}$, and on them the scan of block $c$ stops before $x^c_j$.

The first stage reaches block $c$ with probability $(1-p)^{c-1}$, so the mean number of blocks that
it reaches is $\sum_{c=1}^N(1-p)^{c-1}\le1/p=2^n$.

\emph{Step 3: the influences.} For a coordinate $j$ of block $c$,
$\partial_{(c,j)}Z(x)=\partial_jg(x^c)\prod_{c'\ne c}g(x^{c'})$. The factors are independent and $\E g^2=1$, so
$\Inf_{(c,j)}(Z)=\Inf_j(g)$ and $I(Z)=N\,I(g)$.

\emph{Step 4: the sum.} By \eqref{eq:block-sum} and $\Inf_j(g)\le2\,\Inf_j(h)$, we have
$\sum_jq_j\Inf_j(g)\le6p/n$ and $I(g)\le6/n^2$. The sum of $(1-p)^{c-1}$ over $c\ge1$ is $1/p$.
Therefore
\begin{align*}
I_{\mathcal T}(Z)&\by{Step 3}{=}\sum_{c=1}^N\sum_{j=1}^n\delta_{(c,j)}\,\Inf_j(g)\\
&\by{\eqref{eq:delta-aj}}{\le}\sum_{c=1}^N(1-p)^{c-1}\sum_{j=1}^nq_j\,\Inf_j(g)\;+\;e^{-2n}\,N\,I(g)\\
&\by{\eqref{eq:block-sum}}{\le}\frac1p\cdot\frac{6p}{n}+e^{-2n}\cdot2n\,2^n\cdot\frac{6}{n^2}
=\frac{6}{n}+\frac{12\,(2/e^2)^n}{n},
\end{align*}
and $12\,(2/e^2)^n\le24/e^2<4$, which gives \eqref{eq:real}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real}]
Let $f=\norm{h}^{N}Z=\prod_{c}h(x^c)$. It takes values in $[0,1]$, is increasing and is determined by
$\mathcal T$, and $\Var f=\norm{h}^{2N}\Var Z>0$.

Every influence of $f$ is $\norm h^{2N}$ times the
influence of $Z$, so the ratio $I_{\mathcal T}/\Var$ is the same for $f$ and
for $Z$. By Proposition~\ref{prop:real},
\[
\frac{I_{\mathcal T}(f)}{\Var f}=\frac{I_{\mathcal T}(Z)}{\Var Z}\by{\eqref{eq:real}}{\le}\frac{10}{n\,(1-e^{-2n})}\le\frac{10}{n\,(1-e^{-2})}<\frac{12}{n}.
\]
Since $\log_2n\le n-1$, we have $\log_2D=n+1+2\log_2n\le3n$, so $12/n\le36/\log_2D$.
\end{proof}

The bound \eqref{eq:real} has the right order for the function $Z$. In the proof of
Lemma~\ref{lem:block} the exact values are $\E(1+R')^2=6-(2j+3)\,2^{1-j}$ and
$n^2\norm{h}^2=n^2-2n+3-3p$: the first by the law of $R'$ and
$\sum_{r=1}^{M}r^2\,2^{-r}=6-(M^2+4M+6)\,2^{-M}$ at $M=j-1$, the second by $\E R=1-p$ and
$\E R^2=\sum_{r=1}^n(2r-1)\,2^{-r}=3-(2n+3)\,p$. Hence $q_j\,\Inf_j(h)=p\,\bigl(6-(2j+3)\,2^{1-j}\bigr)/(2n^2)$, and since
$\sum_{j=1}^n(2j+3)\,2^{1-j}=14-(4n+14)\,p$,
\[
\sum_{j=1}^nq_j\,\Inf_j(h)=\frac{p\,\bigl(6n-14+(4n+14)\,p\bigr)}{2n^2}.
\]

By \eqref{eq:delta-exact},
\[
I_{\mathcal T}(Z)=\frac{1-(1-p)^N}{p}\sum_{j=1}^nq_j\,\Inf_j(g)+N(1-p)^{N-1}\sum_{j=1}^n(1-q_j)\,\Inf_j(g).
\]
Since $\Inf_j(g)=\Inf_j(h)/\norm h^2$, the first term is
\[
\bigl(1-(1-p)^N\bigr)\,\frac{6n-14+(4n+14)\,p}{2\,n^2\,\norm h^2},
\]
and $n$ times the first term tends to $3$ as $n\to\infty$, because $(1-p)^N\le e^{-2n}$ and
$\norm h^2=1-2/n+(3-3p)/n^2\to1$.

The second term is at most
$N\cdot2e^{-2n}\cdot6/n^2=24\,(2/e^2)^n/n$, because $(1-p)^{N-1}\le2\,(1-p)^N\le2e^{-2n}$ and
$\sum_j(1-q_j)\Inf_j(g)\le I(g)\le6/n^2$. Since $1-e^{-2n}\le\Var Z\le1$, we get
$n\,I_{\mathcal T}(Z)/\Var Z\to3$.

\section{Balanced signs with small revealment}\label{sec:signs}

The first coordinate of $Z$ is always queried by the tree $\mathcal T$, so the revealment of
$\mathcal T$ is $1$. To make every query probability small, we replace each coordinate of $Z$ by a
balanced Boolean function of new coordinates, a \emph{balanced sign} for short. The replacement keeps
the law of $Z$.

\begin{lemma}\label{lem:tribes}
Let $\ell\ge1$. Take $G=\ell\,2^\ell$ groups $y^1,\dots,y^G\in\cube{\ell}$ and one further coordinate
$\xi\in\{-1,1\}$. A group is \emph{constant} if its $\ell$ coordinates are equal. Let
$B_\ell(y^1,\dots,y^G,\xi)$ be the common value of the coordinates of the first constant group, and
let it be $\xi$ if no group is constant. Then $B_\ell$ is increasing and odd, $I(B_\ell)\le\ell$, and
$B_\ell$ is determined by an algorithm of revealment at most $3/\ell$.
\end{lemma}

\begin{proof}
A group is constant with probability $q_\ell=2^{1-\ell}$. This is the formula for $q_j$ in
Section~\ref{sec:real} at $j=\ell$; here it is the probability of a different event.

\emph{Step 1: odd and increasing.} The map $(y^1,\dots,y^G,\xi)\mapsto(-y^1,\dots,-y^G,-\xi)$ keeps the constant groups, reverses their
values and reverses $\xi$. Hence $B_\ell$ is odd.

Let one coordinate of the group $y^c$ change
from $-1$ to $1$. The groups before $y^c$ stay as they are, and if one of them is constant the value
of $B_\ell$ does not change. Otherwise, if $y^c$ was constant, the value was $-1$; if $y^c$ becomes
constant, the value becomes $1$; and if $y^c$ is constant neither before nor after the change, the
value does not change.

When $\xi$ changes from $-1$ to $1$, the value changes from $-1$ to $1$ or it
does not change. In every case the new value of $B_\ell$ is at least the old one, so $B_\ell$ is
increasing.

\emph{Step 2: the algorithm.} The algorithm goes through the groups in their order. In a group it
queries the coordinates in a uniformly random order until it has seen both signs or has queried the
whole group. A group that shows both signs is not constant.

At the first constant group the
algorithm stops: it has queried the whole of this group and has seen both signs in each earlier
group, so the coordinates queried show that this is the first constant group and give its value. If
no group is constant, the algorithm has seen both signs in every group, and it queries $\xi$. In
both cases the coordinates queried determine $B_\ell$.

\emph{Step 3: the revealment.} Let $X$ be the number of queries in a group that the algorithm
reaches. For $1\le j\le\ell-1$ we have $X>j$ exactly when the first $j$ coordinates queried are
equal, which has probability $2^{1-j}$. Hence $\E X=1+\sum_{j=1}^{\ell-1}2^{1-j}\le3$.

Read in
the order of the queries, the signs of the group are independent and uniform, and they are
independent of the order. The number $X$ is a function of these signs alone, so $X$ is independent
of the order.

A given coordinate is queried exactly when
its place in the order is at most $X$, and this place is uniform on $\{1,\dots,\ell\}$. So, given
that the group is reached, each of its $\ell$ coordinates is queried with probability
$\E X/\ell\le3/\ell$.

The coordinate $\xi$ is queried exactly when no group is constant. Since
$q_\ell G=2^{1-\ell}\cdot\ell\,2^\ell=2\ell$, the event that no group is constant has probability
\[
(1-q_\ell)^G\le e^{-q_\ell G}=e^{-2\ell}\le\frac3\ell .
\]

\emph{Step 4: the influences.} For $\ell=1$ the first group is constant, $B_1=y^1_1$ and
$I(B_1)=1$.

Let $\ell\ge2$ and fix a coordinate of the group $y^c$. Changing this coordinate can change the value
of $B_\ell$ only if none of the groups $y^1,\dots,y^{c-1}$ is constant and the other $\ell-1$
coordinates of $y^c$ have a common value $v$. These two events are independent and have
probabilities $(1-q_\ell)^{c-1}$ and $2^{2-\ell}=2q_\ell$. When both events occur, $B_\ell=v$ if the coordinate equals
$v$, and otherwise $B_\ell=v'$, where $v'$ is the common value of the first constant group among
$y^{c+1},\dots,y^G$, or $\xi$ if none of them is constant.

The argument of Step~1 holds for any
number of groups, so $v'$ is an odd function of $y^{c+1},\dots,y^G$ and $\xi$, and $v'$ is $1$ or
$-1$ with probability $\tfrac12$ each. The value $v'$ is independent of the groups $y^1,\dots,y^c$.
The value of $B_\ell$ changes exactly when
$v'=-v$, which has probability $\tfrac12$ given the two events. So the influence of the coordinate is
\[
(1-q_\ell)^{c-1}\cdot2q_\ell\cdot\tfrac12=q_\ell(1-q_\ell)^{c-1}.
\]

Changing $\xi$ changes the value exactly when no group is constant, so the influence of $\xi$ is
$(1-q_\ell)^G$. Each of the $G$ groups has $\ell$ coordinates. Summing,
\[
I(B_\ell)=\ell\sum_{c=1}^Gq_\ell(1-q_\ell)^{c-1}+(1-q_\ell)^G=\ell\bigl(1-(1-q_\ell)^G\bigr)+(1-q_\ell)^G\le\ell .\qedhere
\]
\end{proof}

The function $B_\ell$ is an odd variant of the tribes function of Ben-Or and Linial~\cite{BL}, which
asks whether some group has all its coordinates equal to $1$. Benjamini, Schramm and Wilson observe
that the tribes function on $D$ coordinates is determined by an algorithm of revealment of order
$1/\log D$ \cite[p.~2]{BSW}.

The balanced Boolean function of \cite[Lemma~2.4]{Ji} likewise returns the first nonzero value among
functions of successive groups of coordinates, and a further coordinate if all these values are $0$.
These functions are products, chosen to put weight on the sets of a single size.

For a balanced Boolean function $B$ and every algorithm that determines
it with revealment $\delta$, the inequality \eqref{eq:OSSS} gives
$\delta\,I(B)\ge\Var B=1$ \cite[Exercise~8.44(c)]{OD}. For $B_\ell$ and the algorithm of Lemma~\ref{lem:tribes} the product
$\delta\,I(B_\ell)$ is at most $3$.

Replacing each coordinate of a function by a function of new coordinates gives a
\emph{composition}: the first function is the outer one and the new functions are the inner ones.

O'Donnell, Saks, Schramm and Servedio describe the decision tree of a composition
\cite[Section~3.5]{OSSS}. The total influence of a composition of two Boolean functions is the product
of their total influences when the inner function is balanced; see \cite[Proposition~3.2(i)]{KS}, in
our notation.

Lemma~\ref{lem:subst} below states both facts for a real outer function and for a
different inner function in each coordinate; its part~(iii) is the case of balanced inner functions
in a formula of O'Donnell and Tan \cite[Proposition~3.2]{OT}. The proof of the lemma uses
Lemma~\ref{lem:query}, a fact about a single algorithm; see also \cite[Lemma~2.3(1)]{OMR}.

\begin{lemma}\label{lem:query}
Let an algorithm on $\cube{D}$, a value of its seed and a coordinate $i$ be given. Whether the
algorithm queries $i$ on the input $x$ does not depend on $x_i$.
\end{lemma}

\begin{proof}
Let $x$ and $x'$ differ only in coordinate $i$. The two runs of the algorithm agree until one of
them queries $i$. If the run on $x$ queries $i$, the run on $x'$ is at the same point and queries
$i$ too. If the run on $x$ never queries $i$, the run on $x'$ is the same run.
\end{proof}

\begin{lemma}\label{lem:subst}
Let $\mathcal A$ be an algorithm that determines $U\colon\cube{D}\to\R$, with query probabilities
$\delta_1,\dots,\delta_D$. For each $i\in[D]$ let $B^{(i)}$ be a balanced Boolean function on a cube of its own, determined by
an algorithm $\mathcal A_i$. Put
\[
V(y^1,\dots,y^D)=U\bigl(B^{(1)}(y^1),\dots,B^{(D)}(y^D)\bigr),
\]
where $y^i$ is a point of the cube of $B^{(i)}$.
\begin{enumerate}
\item[\textup{(i)}] $V$ has the same law as $U$. If $U$ and all $B^{(i)}$ are increasing, so is $V$.
\item[\textup{(ii)}] $V$ is determined by an algorithm that queries every coordinate of $y^i$ with
probability at most $\delta_i$ times the revealment of $\mathcal A_i$.
\item[\textup{(iii)}] $I(V)=\sum_{i=1}^DI(B^{(i)})\,\Inf_i(U)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i).} The points $y^1,\dots,y^D$ are independent and uniform, so the values $B^{(i)}(y^i)$ are
independent with mean zero, and $x=(B^{(1)}(y^1),\dots,B^{(D)}(y^D))$ is uniform on $\cube{D}$. A
composition of increasing functions is increasing.

\emph{(ii).} The combined algorithm runs $\mathcal A$ on $x$ and, when $\mathcal A$ queries $x_i$, runs
$\mathcal A_i$ on $y^i$, with a seed of its own, to find the value $x_i=B^{(i)}(y^i)$.

The combined
algorithm determines $V$. Let an input $y'$
agree with $y$ on the coordinates queried, and let $x'$ be the point with coordinates
$B^{(i)}(y'^i)$. For every $i$ that $\mathcal A$ queries, $x'_i=x_i$, because $\mathcal A_i$
determines $B^{(i)}$. So $x'$ agrees with $x$ on the coordinates that $\mathcal A$ queries, and
$V(y')=U(x')=U(x)=V(y)$, because $\mathcal A$ determines $U$.

For the query probabilities, fix $i$. By Lemma~\ref{lem:query} the event that
$\mathcal A$ queries $x_i$ is a function of the seed of $\mathcal A$ and of the points $y^{i'}$
with $i'\ne i$. So this event is independent of $y^i$ and of the seed of $\mathcal A_i$, and its probability is
$\delta_i$ because $x$ is uniform. Given this event, $\mathcal A_i$ queries a coordinate of $y^i$
with probability at most its revealment. So the coordinate is queried with probability at most
$\delta_i$ times the revealment of $\mathcal A_i$.

\emph{(iii).} For fixed $x_{i'}$, $i'\ne i$, the function $U$ is affine in $x_i$: with
$U_i=\tfrac12(U(x^{i\to1})+U(x^{i\to-1}))$ we have $U(x)=U_i+x_i\,\partial_iU$, and $U_i$ and $\partial_iU$ do not
depend on $x_i$. With $x_i=B^{(i)}(y^i)$ this reads
\[
V(y)=U_i(x)+B^{(i)}(y^i)\cdot\partial_iU(x),
\]
where $U_i(x)$ and $\partial_iU(x)$ do not depend on $y^i$. Hence, for a coordinate $j$ of the point $y^i$,
\[
\partial_jV(y)=\partial_jB^{(i)}(y^i)\cdot \partial_iU(x).
\]

The first factor depends on $y^i$ only and the second on the other points $y^{i'}$ only, and $x$ is
uniform by (i), so
\[
\Inf_j(V)=\E\bigl(\partial_jB^{(i)}(y^i)\bigr)^2\cdot\E\bigl(\partial_iU(x)\bigr)^2=\Inf_j(B^{(i)})\,\Inf_i(U).
\]
Summing over the coordinates $j$ of $y^i$ and then over $i$ gives (iii).
\end{proof}

\begin{proposition}\label{prop:V}
Let $n\ge1$ and $p=2^{-n}$. There are an increasing function $V$ on a cube, with the same law as
the function $Z$ of \eqref{eq:Z}, and an algorithm of revealment at most $3p$ that determines $V$,
such that
\begin{equation}\label{eq:V}
p\,I(V)\;\le\;\frac{22}{n}.
\end{equation}
\end{proposition}

\begin{proof}
Let $\delta_i$ be the probability that the tree $\mathcal T$ queries coordinate $i$ of $Z$, and let
\[
\ell_i=\max\bigl(1,\lceil\delta_i/p\rceil\bigr).
\]

Apply Lemma~\ref{lem:subst} to $U=Z$ and $\mathcal A=\mathcal T$, with $B^{(i)}=B_{\ell_i}$, each on
coordinates of its own. By Lemma~\ref{lem:tribes} each $B_{\ell_i}$ is odd, so it is balanced.

\emph{Step 1: the law of $V$ and the algorithm.} By Lemma~\ref{lem:subst}(i), $V$ has the law of
$Z$, and $V$ is increasing because $Z$ and every $B_{\ell_i}$ are increasing
(Proposition~\ref{prop:real}, Lemma~\ref{lem:tribes}).

By Lemma~\ref{lem:tribes}, $B_{\ell_i}$ is
determined by an algorithm of revealment at most $3/\ell_i$. So by Lemma~\ref{lem:subst}(ii), $V$ is
determined by an algorithm that queries every coordinate of $y^i$ with probability at most
\[
\delta_i\cdot\frac{3}{\ell_i}\;\le\;3p,
\]
because $\ell_i\ge\delta_i/p$.

\emph{Step 2: the total influence.} Since $I(B_{\ell_i})\le\ell_i$ by Lemma~\ref{lem:tribes} and
$\ell_i\le\delta_i/p+1$, we have $p\,I(B_{\ell_i})\le\delta_i+p$, and
\[
p\,I(V)\by{Lemma~\ref{lem:subst}(iii)}{=}p\sum_iI(B_{\ell_i})\,\Inf_i(Z)\;\le\;\sum_i(\delta_i+p)\,\Inf_i(Z)
=I_{\mathcal T}(Z)+p\,I(Z).
\]

By \eqref{eq:real}, $I_{\mathcal T}(Z)\le10/n$. By Step~3 of the proof of
Proposition~\ref{prop:real}, $I(Z)=N\,I(g)$, and by \eqref{eq:block-sum}, $I(g)\le2\,I(h)\le6/n^2$.
Since $pN=2n$,
\[
p\,I(Z)=pN\,I(g)\le2n\cdot\frac{6}{n^2}=\frac{12}{n},\qquad\text{and so}\qquad
I_{\mathcal T}(Z)+p\,I(Z)\le\frac{10}{n}+\frac{12}{n}=\frac{22}{n}.\qedhere
\]
\end{proof}

The same proof with any $0<\lambda\le1$ in place of $p$ in the definition of $\ell_i$ gives an algorithm
of revealment at most $3\lambda$ and a function $V$ with $\lambda\,I(V)\le I_{\mathcal T}(Z)+\lambda\,I(Z)$.

For the algorithm $\mathcal A$ of Proposition~\ref{prop:V} and its revealment $\delta\le3p$ we get
\[
I_{\mathcal A}(V)\by{\eqref{eq:weighted}}{\le}\delta\,I(V)\le3p\,I(V)\by{\eqref{eq:V}}{\le}\frac{66}{n},
\]
while $\Var V=\Var Z\ge1-e^{-2n}$ by Proposition~\ref{prop:real}. So an
inequality $\Var f\le C\,\delta\,I(f)$ for real functions, applied to $f=V$, gives
$1-e^{-2n}\le66\,C/n$, that is, $C\ge n\,(1-e^{-2n})/66$.
Proposition~\ref{prop:logD} below gives $C\ge n/1900$ for functions on at most $2^{12n}$ coordinates,
while $V$ has more than $2^{2^n}$.

\section{A Boolean function with its weight on low degrees}\label{sec:boolean}

The function $V$ of Proposition~\ref{prop:V} takes real values. Subtracting its reflection
$x\mapsto V(-x)$ gives an odd function $Y$, and the sign of a sum of many independent copies of $Y$,
with one further coordinate for the value when the sum is $0$, takes values in $\{-1,1\}$.

For a pair of correlated inputs the two sums are close to a pair of
correlated Gaussian variables, and $I(Y)$ controls their correlation. When the correlation is close
to $1$, the two signs differ with small probability, and this probability bounds the weight of the
sign on high degrees (Lemma~\ref{lem:noise}).

\begin{lemma}\label{lem:odd}
Let $V\colon\cube{D}\to\R$ be increasing and determined by an algorithm of revealment $\delta_V$.
Then
\[
Y(x)=V(x)-V(-x)
\]
is increasing and odd, $\E Y^2\ge2\Var V$, $I(Y)\le4\,I(V)$, and $Y$ is determined by an algorithm of
revealment at most $2\delta_V$.
\end{lemma}

\begin{proof}
\emph{Step 1: increasing and odd.} The functions $x\mapsto V(x)$ and $x\mapsto-V(-x)$ are increasing,
so their sum $Y$ is increasing, and $Y(-x)=V(-x)-V(x)=-Y(x)$.

\emph{Step 2: the total influence.} Since $\chi_S(-x)=(-1)^{\abs{S}}\chi_S(x)$, the Fourier
coefficient of $x\mapsto V(-x)$ at $S$ is $(-1)^{\abs S}\,\widehat V(S)$. So $\widehat Y(S)=2\widehat V(S)$ for odd $\abs{S}$
and $\widehat Y(S)=0$ for even $\abs{S}$. Hence
\[
I(Y)=\sum_S\abs S\,\widehat Y(S)^2=4\sum_{\abs{S}\text{ odd}}\abs{S}\,\widehat V(S)^2\;\le\;4\sum_S\abs S\,\widehat V(S)^2=4\,I(V).
\]

\emph{Step 3: the second moment.} The function $x\mapsto V(-x)$ is decreasing and has the variance of $V$. By Harris's
inequality~\cite{Harris}, an increasing event and a decreasing event on the cube are negatively
correlated. More generally, an increasing function $\varphi$ and a decreasing function $\psi$ on the
cube have covariance at most $0$. For one coordinate this holds because
$\Cov(\varphi,\psi)=\tfrac14(\varphi(1)-\varphi(-1))(\psi(1)-\psi(-1))$.

For $D$ coordinates,
\[
\Cov(\varphi,\psi)=\E\Cov(\varphi,\psi\mid x_D)+\Cov\bigl(\E[\varphi\mid x_D],\E[\psi\mid x_D]\bigr).
\]
The first term is at most $0$ by induction on $D$, and the second by the case of one coordinate, since
$\E[\varphi\mid x_D]$ is increasing in $x_D$ and $\E[\psi\mid x_D]$ is decreasing. Therefore
\[
\E Y^2=\Var Y=2\Var V-2\Cov\bigl(V(x),V(-x)\bigr)\ge2\Var V .
\]

\emph{Step 4: the algorithm.} The algorithm for $Y$ runs the algorithm for $V$ on $x$ and then on $-x$; when the second run asks for
coordinate $i$ of $-x$, it queries $x_i$. The two runs determine $V(x)$ and $V(-x)$.

The input $-x$ is uniform, so each run queries $x_i$
with probability at most $\delta_V$, and both runs together with probability at most $2\delta_V$.
\end{proof}

For $0<\theta<1$, a pair $(x,x')$ of points of $\cube{D}$ is \emph{$\theta$-correlated} if $x$ is
uniform and, independently for each $i$, the coordinate $x'_i$ equals $x_i$ with probability $\theta$
and is an independent uniform sign with probability $1-\theta$. Then $\E[x_ix'_i]=\theta$, the pairs
$(x_i,x'_i)$ are independent, and for all real functions $\varphi$, $\psi$ on the cube
\begin{equation}\label{eq:noise}
\E\bigl[\varphi(x)\psi(x')\bigr]=\sum_S\theta^{\abs{S}}\,\widehat\varphi(S)\,\widehat\psi(S)
\end{equation}
because $\E[\chi_S(x)\chi_T(x')]$ equals $\theta^{\abs S}$ if $S=T$ and $0$ otherwise; compare
\cite[Proposition~2.47]{OD}, and \cite[Theorem~2.49]{OD} for $\varphi=\psi$.

\begin{lemma}\label{lem:noise}
Let $k\ge1$ be an integer and let $(x,x')$ be $\theta$-correlated with $\theta=e^{-1/k}$.
\begin{enumerate}
\item[\textup{(i)}] For every $\varphi\colon\cube{D}\to\R$ we have
$\E\bigl(\varphi(x)-\varphi(x')\bigr)^2\le2\,I(\varphi)/k$.
\item[\textup{(ii)}] For every Boolean function $f$ on $\cube{D}$,
\[
\sum_{\abs{S}\ge k}\widehat f(S)^2\;\le\;\frac{2}{1-e^{-1}}\,\Pr\bigl(f(x)\ne f(x')\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i).} The points $x$ and $x'$ are uniform, so
$\E\varphi(x)^2=\E\varphi(x')^2=\sum_S\widehat\varphi(S)^2$, and
\[
\E\bigl(\varphi(x)-\varphi(x')\bigr)^2=2\sum_S\widehat\varphi(S)^2-2\,\E\bigl[\varphi(x)\varphi(x')\bigr]
\by{\eqref{eq:noise}}{=}2\sum_S\bigl(1-\theta^{\abs{S}}\bigr)\,\widehat\varphi(S)^2 .
\]
Since $1-\theta^{\abs{S}}=1-e^{-\abs{S}/k}\le\abs{S}/k$, the right side is at most
$\tfrac2k\sum_S\abs S\,\widehat\varphi(S)^2=2\,I(\varphi)/k$.

\emph{(ii).} The number $(f(x)-f(x'))^2$ is $4$ if $f(x)\ne f(x')$ and $0$ otherwise. Every term of
the last sum in the display of (i) is nonnegative, and $1-\theta^{\abs S}\ge1-e^{-1}$ for
$\abs S\ge k$. So, with $\varphi=f$,
\[
4\Pr\bigl(f(x)\ne f(x')\bigr)=2\sum_S(1-\theta^{\abs{S}})\,\widehat f(S)^2
\ge2\,(1-e^{-1})\sum_{\abs{S}\ge k}\widehat f(S)^2 .\qedhere
\]
\end{proof}

The probability $\Pr(f(x)\ne f(x'))$ is the noise sensitivity of $f$ at correlation $\theta$. The bound
(ii) of the weight at high degrees by the noise sensitivity goes back to Klivans, O'Donnell and
Servedio~\cite{KOS}; see \cite[Proposition~3.3 and Exercise~3.3]{OD}.

Let $Y\colon\cube{D}\to\R$ be odd and increasing, with $\E Y^2>0$. For $m\ge1$ take $m$ points
$x^1,\dots,x^m\in\cube{D}$ and one further coordinate $\xi\in\{-1,1\}$, and put
\begin{equation}\label{eq:fm}
W_m=\sum_{c=1}^mY(x^c),\qquad
f_m(x^1,\dots,x^m,\xi)=\begin{cases}1&\text{if }W_m>0,\\-1&\text{if }W_m<0,\\\xi&\text{if }W_m=0.\end{cases}
\end{equation}

The function $f_m$ is the sign of a sum of independent copies of $Y$. For the majority function,
where the summands are the coordinates themselves, the computation of the next proposition is carried
out in \cite[Section~5.2]{OD}.

Liu also takes the sign of a sum of differences of independent copies, with a further balanced sign
when the sum is $0$, and
uses the central limit theorem to bound from below the weight on a prescribed set of sizes
\cite[Section~4]{Liu}. The next proposition bounds the weight on the sets of size at least $k$ from
above.

\begin{proposition}\label{prop:sum}
Let $Y\colon\cube{D}\to\R$ be odd and increasing with $\E Y^2>0$, determined by an algorithm of
revealment $\delta_Y$, and let $W_m$ and $f_m$ be as in \eqref{eq:fm}.
\begin{enumerate}
\item[\textup{(i)}] The function $f_m\colon\cube{mD+1}\to\{-1,1\}$ is increasing and odd.
\item[\textup{(ii)}] $f_m$ is determined by an algorithm of revealment at most
$\max\bigl(\delta_Y,\Pr(W_m=0)\bigr)$, and $\Pr(W_m=0)\to0$ as $m\to\infty$.
\item[\textup{(iii)}] For every integer $k\ge1$,
\[
\limsup_{m\to\infty}\ \sum_{\abs{S}\ge k}\widehat{f_m}(S)^2\;\le\;\frac{1}{1-e^{-1}}\,
\sqrt{\frac{I(Y)}{k\,\E Y^2}} .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: increasing and odd.} The sum $W_m$ is increasing and odd in $(x^1,\dots,x^m)$. Let the
input increase. If $W_m$ was positive it stays positive, and the value of $f_m$ stays $1$. If $W_m$
was $0$, the value of $f_m$ was $\xi$, and afterwards it is $1$ or the new value of $\xi$, which is
at least the old one. If $W_m$ was negative the value of $f_m$ was $-1$, the least possible. So $f_m$
is increasing.

Under the map $(x^1,\dots,x^m,\xi)\mapsto(-x^1,\dots,-x^m,-\xi)$ the sum $W_m$ and
the coordinate $\xi$ change sign, so $f_m$ does.

\emph{Step 2: the algorithm.} The algorithm for $f_m$ determines $Y(x^c)$ for every $c$ by the algorithm for
$Y$ and queries $\xi$ only if $W_m=0$. So a coordinate of $x^c$ is queried with probability at most
$\delta_Y$, and $\xi$ with probability $\Pr(W_m=0)$.

Let $\sigma^2=\E Y^2$. The summands $Y(x^c)$ are independent,
bounded, with mean zero and variance $\sigma^2>0$, so by the central limit theorem
$W_m/(\sigma\sqrt m)$ converges in law to a standard normal variable $\Gamma$. For every $\eta>0$,
\[
\limsup_{m\to\infty}\Pr(W_m=0)\le\lim_{m\to\infty}\Pr\bigl(\abs{W_m}\le\eta\sigma\sqrt m\bigr)
=\Pr(\abs{\Gamma}\le\eta)\le\eta ,
\]
because the density of $\Gamma$ is less than $\tfrac12$. Hence $\Pr(W_m=0)\to0$.

\emph{Step 3: a correlated pair of inputs.} Let $\theta=e^{-1/k}$ and let
$\bigl((x^1,\dots,x^m,\xi),(x'^1,\dots,x'^m,\xi')\bigr)$ be $\theta$-correlated, with sums $W_m$ and
$W'_m$. Put
\[
\gamma=\frac{\E[Y(x^1)Y(x'^1)]}{\E Y^2}.
\]

By \eqref{eq:noise}, $\E[Y(x^1)Y(x'^1)]=\sum_S\theta^{\abs S}\,\widehat Y(S)^2\ge0$, so $\gamma\ge0$.
Since $\E Y(x^1)^2=\E Y(x'^1)^2=\E Y^2$,
\[
0\;\le\;2(1-\gamma)\,\E Y^2=\E\bigl(Y(x^1)-Y(x'^1)\bigr)^2\by{Lemma~\ref{lem:noise}(i)}{\le}\frac{2\,I(Y)}{k},
\]
so
\begin{equation}\label{eq:gamma}
0\le1-\gamma\le\frac{I(Y)}{k\,\E Y^2}.
\end{equation}

The pairs $(Y(x^c),Y(x'^c))$, $c=1,\dots,m$, are independent and identically distributed, bounded,
with mean zero, variances $\sigma^2$ and covariance $\gamma\sigma^2$. By the central limit theorem for
independent identically distributed random vectors in the plane (\cite[Section~5.2 and
Exercise~5.33]{OD} has a statement with an error bound), $(W_m,W'_m)/(\sigma\sqrt m)$ converges in law to a Gaussian pair $(\Gamma,\Gamma')$ of
standard normal variables with correlation $\gamma$.

\emph{Step 4: the probability of disagreement in the limit.} If $f_m$ takes different values at the
two inputs, then $W_mW'_m<0$, or $W_m=0$, or $W'_m=0$, so that $W_mW'_m\le0$. The set
$\{(w,w'):ww'\le0\}$ is closed, so the convergence in law of Step~3 gives the second inequality
below (the probability of a closed set is upper semicontinuous under convergence in law). Since $\Pr(\Gamma\Gamma'=0)=0$,
\[
\limsup_{m\to\infty}\Pr\bigl(f_m\ne f'_m\bigr)\le\limsup_{m\to\infty}\Pr\bigl(W_mW'_m\le0\bigr)
\le\Pr(\Gamma\Gamma'\le0)=\Pr(\Gamma\Gamma'<0)=\frac{\arccos\gamma}{\pi},
\]
where $f'_m$ is the value at the second input.

The equality $\Pr(\Gamma\Gamma'<0)=(\arccos\gamma)/\pi$ is Sheppard's
formula \cite[\S27]{Sheppard}, \cite[Sections~5.2 and~11.1]{OD}: $\Gamma$ and $\Gamma'$ are the inner products of a standard Gaussian
vector of the plane with two unit vectors at angle $\arccos\gamma$, and their signs differ exactly when the
direction of the Gaussian vector lies in one of two opposite sectors of that angle.

\emph{Step 5: conclusion.} By Step~3, $0\le\gamma\le1$. Put $t=\sqrt{(1-\gamma)/2}$, so that
$0\le t\le1/\sqrt2$ and $\arccos\gamma=2\arcsin t$. The function $\arcsin$ is convex on $[0,1]$, with
$\arcsin0=0$ and $\arcsin(1/\sqrt2)=\tfrac\pi4$, so $\arcsin t\le t\cdot\tfrac\pi4\sqrt2$ for
$0\le t\le1/\sqrt2$. Hence
\[
\arccos\gamma=2\arcsin t\;\le\;2t\cdot\frac\pi4\sqrt2=\frac\pi2\sqrt{1-\gamma}.
\]

By Lemma~\ref{lem:noise}(ii), applied to $f_m$ and to the pair of inputs of Step~3, the weight
$\sum_{\abs S\ge k}\widehat{f_m}(S)^2$ is at most $\tfrac{2}{1-e^{-1}}\Pr(f_m\ne f'_m)$. Therefore
\[
\limsup_{m\to\infty}\sum_{\abs{S}\ge k}\widehat{f_m}(S)^2
\by{Step 4}{\le}\frac{2}{1-e^{-1}}\cdot\frac{\arccos\gamma}{\pi}\le\frac{\sqrt{1-\gamma}}{1-e^{-1}}
\by{\eqref{eq:gamma}}{\le}\frac{1}{1-e^{-1}}\sqrt{\frac{I(Y)}{k\,\E Y^2}}.\qedhere
\]
\end{proof}

The upper bound of Step~4 is the limit of the probability of disagreement: this probability converges
to $(\arccos\gamma)/\pi$, because the set $\{(w,w'):ww'<0\}$ is open and $f_m$ takes different values at
the two inputs whenever $W_mW'_m<0$.

\begin{proof}[Proof of Theorem~\ref{thm:boolean}]
\emph{Step 1: the function $Y$.} Let $p=2^{-n}$, let $V$ be the function of Proposition~\ref{prop:V} and let $Y(x)=V(x)-V(-x)$.

The
algorithm of Proposition~\ref{prop:V} has revealment at most $3p$. So by
Lemma~\ref{lem:odd}, $Y$ is odd and increasing and is determined by an algorithm of revealment
$\delta_Y\le2\cdot3p=6p$, and
\[
I(Y)\le4\,I(V)\by{\eqref{eq:V}}{\le}\frac{88}{pn},\qquad
\E Y^2\ge2\Var V=2\Var Z\ge2\,(1-e^{-2}).
\]
Here $\Var V=\Var Z$ because $V$ has the law of $Z$, and $\Var Z\ge1-e^{-2n}$ by
Proposition~\ref{prop:real}. Hence $I(Y)/\E Y^2\le44/\bigl((1-e^{-2})\,pn\bigr)\le51/(pn)$.

\emph{Step 2: the choice of $m$.} By Proposition~\ref{prop:sum}(iii),
\[
\limsup_{m\to\infty}\sum_{\abs{S}\ge k}\widehat{f_m}(S)^2\le\frac{\sqrt{51}}{1-e^{-1}}\cdot
\frac{1}{\sqrt{kpn}}<\frac{11.3}{\sqrt{kpn}}\le\frac{11.3}{12}\,\eps
\]
for $k=\lceil144\,2^n/(\eps^2n)\rceil$, since then $kpn\ge144/\eps^2$. The right side is less than
$\eps$, and $\Pr(W_m=0)\to0$ by Proposition~\ref{prop:sum}(ii). So we can choose $m$ so large that
$\sum_{\abs S\ge k}\widehat{f_m}(S)^2\le\eps$ and $\Pr(W_m=0)\le6p$, and we let $f=f_m$.

\emph{Step 3: the weight on the degrees $1$ to $k$.} By Proposition~\ref{prop:sum}(i) and~(ii), $f$ is
increasing and odd and is determined by an algorithm of revealment at most
$\max\bigl(\delta_Y,\Pr(W_m=0)\bigr)\le6p$.

Since $f$ is odd,
$\widehat f(\emptyset)=0$, and $\sum_S\widehat f(S)^2=\E f^2=1$. Therefore
\[
\sum_{1\le\abs{S}\le k}\widehat f(S)^2=1-\sum_{\abs S>k}\widehat f(S)^2\;\ge\;1-\sum_{\abs S\ge k}\widehat f(S)^2\;\ge\;1-\eps .
\]
The number of coordinates of $f$ is $mD_V+1$, where
$D_V$ is the number of coordinates of $V$.
\end{proof}

With $\eps=n^{-1/4}$ and $n\ge2$, Theorem~\ref{thm:boolean} gives functions with
$k\delta\le870/(\eps^2n)=870/\sqrt n$ whose weight on the degrees $1$ to $k$ is at least $1-n^{-1/4}$. So if a
function $\Psi$ satisfies $\sum_{1\le\abs S\le k}\widehat f(S)^2\le\Psi(k\delta)\norm f^2$ for every
$k$ and every $f$ that is determined by an algorithm of revealment $\delta$, then
$\Psi(k\delta)\ge1-n^{-1/4}$ for these functions, at points $k\delta\le870/\sqrt n$ that tend to $0$.
Therefore $\limsup_{u\to0}\Psi(u)\ge1$.

For the function $f$ of Theorem~\ref{thm:boolean}, each degree $j\le k$ carries weight at most
$j\delta\le k\delta$ by \eqref{eq:SS}. So the weight $1-\eps$ is spread over at least
$(1-\eps)/(k\delta)$ degrees.

For the same function $f$, \eqref{eq:OSSS} and \eqref{eq:weighted} give $1=\Var f\le\delta\,I(f)$, so
$I(f)=\sum_S\abs S\widehat f(S)^2\ge1/\delta$. The
degrees up to $k$ contribute at most $k$ to this sum, so the sets of degree above $k$ contribute at
least $1/\delta-k$.

By Theorem~\ref{thm:boolean} the sets of
degree above $k$ carry weight at most $\eps$. So the mean of $\abs S$ over these sets, with weights
proportional to $\widehat f(S)^2$, is at least $(1/\delta-k)/\eps$. This bound is positive when
$k\delta<1$.

\section{The number of coordinates}\label{sec:dimension}

The functions of Sections~\ref{sec:signs} and~\ref{sec:boolean} have very many coordinates. The
sign $B_\ell$ has $\ell^2\,2^\ell+1$ of them, and the proof of Proposition~\ref{prop:V} uses
$B_{2^n}$, with more than $2^{2^n}$ coordinates, for the first coordinate of $Z$, which the tree
$\mathcal T$ always queries. The proof of Theorem~\ref{thm:boolean} obtains the number $m$ of copies
from a limit. The sign $B_\ell$ gives the constants of Theorem~\ref{thm:boolean}.

A tree of AND and OR gives balanced signs
$B^\circ_\ell$ with larger constants on a number of coordinates that is polynomial in $\ell$. With $B^\circ_\ell$ in place
of $B_\ell$, the function $Y$ in the proof of Theorem~\ref{thm:boolean} has at most $2^{12n}$
coordinates (Proposition~\ref{prop:logD}).

The sign of the first copy of $Y$ whose absolute value
exceeds a threshold, in place of the sign of a sum, then gives Theorem~\ref{thm:explicit}, a form of
Theorem~\ref{thm:boolean} with an explicit bound on the number of coordinates.

\subsection{Balanced signs from a tree of AND and OR}

Define functions $A_s\colon\cube{2^s}\to\{-1,1\}$ and numbers $\mu_s=\Pr(A_s=1)$ for
$s=0,1,2,\dots$ as follows: $A_0(y)=y$, and for $y,y'\in\cube{2^s}$
\[
A_{s+1}(y,y')=\begin{cases}\min\bigl(A_s(y),A_s(y')\bigr)&\text{if }\mu_s\ge\tfrac12,\\[2pt]
\max\bigl(A_s(y),A_s(y')\bigr)&\text{if }\mu_s<\tfrac12.\end{cases}
\]
With $1$ read as true, the minimum is the AND and the maximum is the OR of the two values.

We call
$\mu_s\ge\tfrac12$ the first case and $\mu_s<\tfrac12$ the second case. Each $A_s$ is
increasing. Let $\nu_s=\max(\mu_s,1-\mu_s)$.

The algorithm $\mathcal R_{s+1}$ for
$A_{s+1}$ chooses one of the two halves $y$, $y'$ of the input with probability $\tfrac12$ each
and determines the value of $A_s$ on the chosen half by $\mathcal R_s$. If this value already determines $A_{s+1}$, that is, if it is
$-1$ in the first case or $1$ in the second, the algorithm stops. Otherwise it determines $A_s$ on
the other half by $\mathcal R_s$. The algorithm $\mathcal R_0$ queries the single coordinate.

The random choice of the half that is treated first goes back to Snir \cite[Section~7]{Snir}, and
Saks and Wigderson analyze this algorithm for trees of AND and OR \cite[Example~1.1]{SW}.

\begin{lemma}\label{lem:andor}
For every $s\ge0$:
\begin{enumerate}
\item[\textup{(i)}] $\tfrac14\le\mu_s\le\tfrac34$;
\item[\textup{(ii)}] $I(A_{s+1})=2\nu_s\,I(A_s)$, and $I(A_{s+2})\ge\sqrt2\,I(A_s)$;
\item[\textup{(iii)}] $\mathcal R_s$ queries every coordinate with the same probability $\rho_s$, and
$\rho_s\,I(A_s)=4\mu_s(1-\mu_s)\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The two halves $y$ and $y'$ are independent, so
\[
\mu_{s+1}=\mu_s^2\quad\text{in the first case},\qquad1-\mu_{s+1}=(1-\mu_s)^2\quad\text{in the second.}
\]

\emph{(i).} We use induction on $s$, starting from $\mu_0=\tfrac12$. If $\tfrac12\le\mu_s\le\tfrac34$, the
first case applies and $\tfrac14\le\mu_{s+1}=\mu_s^2\le\tfrac9{16}$. If $\tfrac14\le\mu_s<\tfrac12$, the
second case applies and $\tfrac14<1-\mu_{s+1}=(1-\mu_s)^2\le\tfrac9{16}$, so $\tfrac7{16}\le\mu_{s+1}<\tfrac34$.

\emph{(ii).} In the first case, changing a coordinate of $y$ changes $A_{s+1}(y,y')$ exactly when
it changes $A_s(y)$ and $A_s(y')=1$. These events are independent, and the event $A_s(y')=1$ has probability
$\mu_s=\nu_s$. In the second case the condition is $A_s(y')=-1$, of probability $1-\mu_s=\nu_s$.
Both halves contribute equally, so $I(A_{s+1})=2\nu_s\,I(A_s)$.

In both cases $A_{s+1}$ takes one of its two values with probability $\nu_s^2$, so
$\nu_{s+1}=\max(\nu_s^2,1-\nu_s^2)$, and
\[
2\nu_s\cdot2\nu_{s+1}=\begin{cases}4\nu_s^3&\text{if }\nu_s\ge1/\sqrt2,\\[2pt]
4\nu_s(1-\nu_s^2)&\text{if }\tfrac12\le\nu_s<1/\sqrt2.\end{cases}
\]
In the first line $4\nu_s^3\ge4\cdot2^{-3/2}=\sqrt2$. The function of $\nu_s$ in the second line is
concave, and its values at $\tfrac12$ and at $1/\sqrt2$ are $\tfrac32$ and $\sqrt2$, so it is at least
$\sqrt2$ between these two points.

Applying the first identity of (ii) twice,
\[
I(A_{s+2})=2\nu_{s+1}\,I(A_{s+1})=2\nu_{s+1}\cdot2\nu_s\,I(A_s)\;\ge\;\sqrt2\,I(A_s).
\]

\emph{(iii).} The algorithm $\mathcal R_{s+1}$ runs $\mathcal R_s$ on a given half if this half is
chosen first, or if the other half is chosen first and the value of $A_s$ on it does not
determine $A_{s+1}$. The value on the other half does not determine $A_{s+1}$ when it is $1$ in the
first case and $-1$ in the second, which has probability $\nu_s$. So the event has probability
$\tfrac12+\tfrac12\nu_s$, and it depends only on the choice and on the other half. Hence, by
induction on $s$, the algorithm $\mathcal R_{s+1}$ queries every coordinate with the same probability
$\rho_{s+1}=\tfrac12(1+\nu_s)\rho_s$.

With the first identity of (ii),
\[
\rho_{s+1}I(A_{s+1})=\tfrac12(1+\nu_s)\rho_s\cdot2\nu_s\,I(A_s)=\nu_s(1+\nu_s)\,\rho_sI(A_s).
\]

The numbers $4\mu_s(1-\mu_s)$ satisfy the same recursion. In the first case $\mu_{s+1}=\mu_s^2$ and
$\nu_s=\mu_s$, so
\[
4\mu_{s+1}(1-\mu_{s+1})=4\mu_s^2(1-\mu_s^2)=\mu_s(1+\mu_s)\cdot4\mu_s(1-\mu_s)=\nu_s(1+\nu_s)\cdot4\mu_s(1-\mu_s).
\]
In the second case $1-\mu_{s+1}=(1-\mu_s)^2$ and $\nu_s=1-\mu_s$, so
\begin{align*}
4\mu_{s+1}(1-\mu_{s+1})&=4\bigl(1-(1-\mu_s)^2\bigr)(1-\mu_s)^2=(1-\mu_s)(2-\mu_s)\cdot4\mu_s(1-\mu_s)\\
&=\nu_s(1+\nu_s)\cdot4\mu_s(1-\mu_s).
\end{align*}

For $s=0$ we have $\rho_0I(A_0)=1=4\mu_0(1-\mu_0)$. So $\rho_sI(A_s)=4\mu_s(1-\mu_s)$ for every $s$,
and $4\mu_s(1-\mu_s)\le1$.
\end{proof}

The identity in (iii) says that \eqref{eq:OSSS} holds with equality for $A_s$ and $\mathcal R_s$,
because the right side of \eqref{eq:OSSS} is $\rho_s\,I(A_s)$ and $\Var A_s=1-(2\mu_s-1)^2=4\mu_s(1-\mu_s)$.

O'Donnell, Saks, Schramm and Servedio show that \eqref{eq:OSSS} is an equality for the decision
trees that they call separated; these include the trees in which every coordinate labels at most one
node, and the compositions of separated trees on disjoint sets of coordinates
\cite[Section~3.5]{OSSS}. For each value of the seed, the tree of $\mathcal R_{s+1}$ is such a
composition: the outer tree queries one of two coordinates and then, if needed, the other, and the
inner trees are trees of $\mathcal R_s$ on the two halves.

\begin{lemma}\label{lem:small}
For every $\ell\ge1$ there is an increasing odd function $B^\circ_\ell$ with values in $\{-1,1\}$ on at
most $4\ell^4\lceil3\ln(2\ell)\rceil+1$ coordinates, with $I(B^\circ_\ell)\le9\ell$, that is
determined by an algorithm of revealment at most $2/\ell$.
\end{lemma}

\begin{proof}
\emph{Step 1: the choice of $s$.} Since $I(A_0)=1$, the inequality of
Lemma~\ref{lem:andor}(ii) gives $I(A_{2j})\ge2^{j/2}$, which is at
least $\ell$ for $j=\lceil2\log_2\ell\rceil$. So there is a least index $s$ with $I(A_s)\ge\ell$, and
\[
s\le2\lceil2\log_2\ell\rceil\le4\log_2\ell+2,\qquad\text{so that}\qquad2^s\le4\ell^4 .
\]

Write $A=A_s$, $\mu=\mu_s$, $\rho=\rho_s$; the
function $A$ has $2^s$ coordinates. If $s=0$ then $I(A)=1$. If $s\ge1$ then
$I(A_{s-1})<\ell$, and Lemma~\ref{lem:andor}(i) gives $\nu_{s-1}\le\tfrac34$, so
\[
I(A)\by{Lemma~\ref{lem:andor}(ii)}{=}2\nu_{s-1}\,I(A_{s-1})<2\cdot\tfrac34\cdot\ell=\tfrac32\ell .
\]
In both cases
$I(A)\le\tfrac32\ell$. By Lemma~\ref{lem:andor}(iii), $\rho\,I(A)\le1$, so $\rho\le1/I(A)\le1/\ell$.

\emph{Step 2: the function.} The function $A$ has the influence and the query probability that we
need, but its mean $2\mu-1$ may differ from zero, so we make an odd function from it. Take $G=\lceil3\ln(2\ell)\rceil$ groups $y^1,\dots,y^G\in\cube{2^s}$ and
one further coordinate $\xi$. Let $B^\circ_\ell(y^1,\dots,y^G,\xi)=A(y^c)$ for the first $c$ with
$A(y^c)\ne A(-y^c)$, and $B^\circ_\ell=\xi$ if there is no such $c$.

Let $v_{G+1}=\xi$ and let $v_c$ be
the value of the same rule applied to $y^c,\dots,y^G,\xi$. Then
\[
v_c=\operatorname{maj}\bigl(A(y^c),\,-A(-y^c),\,v_{c+1}\bigr),
\]
the majority of three signs: if $A(y^c)\ne A(-y^c)$ the first two signs are equal to $A(y^c)$, and
otherwise they cancel.

The functions $y\mapsto A(y)$ and $y\mapsto-A(-y)$ are increasing, and the
majority is increasing, so $B^\circ_\ell=v_1$ is increasing by induction.

Under the map
that replaces every $y^c$ by $-y^c$ and $\xi$ by $-\xi$, the three signs become $A(-y^c)$, $-A(y^c)$ and, by induction,
$-v_{c+1}$. These are the negatives of the second, the first and the third sign. The majority does
not depend on the order of the three signs and changes sign when all three do, so $v_c$ changes
sign. Hence $B^\circ_\ell$ is odd.

The function $B^\circ_\ell$ has $G\cdot2^s+1\le4\ell^4\lceil3\ln(2\ell)\rceil+1$ coordinates.

\emph{Step 3: the probability of $A(y)\ne A(-y)$.} The events $\{A(y)=1\}$ and $\{A(-y)=1\}$ are
increasing and decreasing and have probability $\mu$. By Harris's inequality, the probability that
both occur is at most $\mu^2$. In the same way, both fail with probability at most $(1-\mu)^2$. So
the probability $\kappa=\Pr(A(y)\ne A(-y))$ satisfies
\[
\kappa\ge1-\mu^2-(1-\mu)^2=2\mu(1-\mu)\ge\tfrac38
\]
by Lemma~\ref{lem:andor}(i).

\emph{Step 4: the algorithm.} For $c=1,2,\dots$ the algorithm determines $A(y^c)$ by $\mathcal R_s$,
and $A(-y^c)$ by $\mathcal R_s$ run on $-y^c$ with a new seed. The algorithm stops at the first $c$ with
$A(y^c)\ne A(-y^c)$. If there is none, it queries $\xi$.

The group $y^c$ is reached with probability
$(1-\kappa)^{c-1}\le1$, and each of the two runs queries a given coordinate of this group with probability
$\rho$. So a coordinate of a group is queried with probability at most $2\rho\le2/\ell$.

The
coordinate $\xi$ is queried with probability
\[
(1-\kappa)^G\by{Step 3}{\le}\bigl(\tfrac58\bigr)^{G}\le\bigl(\tfrac58\bigr)^{3\ln(2\ell)}=(2\ell)^{-3\ln(8/5)}\le\frac1\ell,
\]
because $3\ln(8/5)>1$.

\emph{Step 5: the influences.} Changing a coordinate of $y^c$ can change the value of $B^\circ_\ell$ only if the
group is reached and the change alters $A(y^c)$ or $A(-y^c)$. Whether the group is reached depends
on the earlier groups only. The functions $y\mapsto A(y)$ and $y\mapsto A(-y)$ have the same
influences. Hence the coordinates of $y^c$ have total influence at most $(1-\kappa)^{c-1}\cdot2\,I(A)$.

The coordinate $\xi$ has influence at most $1$. With $I(A)\le\tfrac32\ell$ from Step~1 and
$\kappa\ge\tfrac38$ from Step~3,
\[
I(B^\circ_\ell)\le\sum_{c=1}^G(1-\kappa)^{c-1}\cdot2\,I(A)+1\le\frac{2\,I(A)}{\kappa}+1\le2\cdot\frac32\ell\cdot\frac83+1=8\ell+1\le9\ell .\qedhere
\]
\end{proof}

Step~2 of the last proof uses a construction of Bioch and Ibaraki~\cite{BI}. The dual of a Boolean
function $B$ is $B^d(y)=-B(-y)$. For a Boolean function $B\le B^d$ and an odd Boolean function $B'$,
Bioch and Ibaraki define the extension $\max(B,\min(B^d,B'))$ of $B$ by $B'$, and they observe that it is odd, and
increasing when $B$ and $B'$ are.

In our notation, the majority of $A(y)$, $-A(-y)$ and $v$ is the
extension of $\min(A(y),-A(-y))$ by $v$.

\subsection{A real function with small revealment}

We repeat the replacement of Section~\ref{sec:signs} with the functions $B^\circ_\ell$ of
Lemma~\ref{lem:small}.

\begin{proposition}\label{prop:logD}
Let $n\ge1$ and $p=2^{-n}$. There are $D$ with $2^n\le D\le2^{12n}$, an odd increasing function
$Y\colon\cube{D}\to\R$ and an algorithm of revealment $\delta_Y\le4p$ that determines $Y$, such that
\begin{equation}\label{eq:logD}
\delta_Y\,I(Y)\;\le\;\frac{1900}{n}\,\Var Y .
\end{equation}
In particular $I_{\mathcal A}(Y)\le\delta_Y\,I(Y)\le(22800/\log_2D)\Var Y$ for this algorithm
$\mathcal A$.
\end{proposition}

\begin{proof}
\emph{Step 1: the function $V$.} Apply Lemma~\ref{lem:subst} to $U=Z$ and to the tree $\mathcal T$ as in the proof of
Proposition~\ref{prop:V}, with the same numbers $\ell_i=\max(1,\lceil\delta_i/p\rceil)$ and with the functions $B^\circ_{\ell_i}$ of Lemma~\ref{lem:small} in place of
$B_{\ell_i}$. By Lemma~\ref{lem:subst}(i) and~(ii) the resulting function
$V$ is increasing, has the law of $Z$, and is determined by an algorithm that queries every
coordinate of $y^i$ with probability at most $\delta_i\cdot2/\ell_i\le2p$.

Since
$I(B^\circ_{\ell_i})\le9\ell_i\le9(\delta_i/p+1)$,
\begin{align*}
p\,I(V)&\by{Lemma~\ref{lem:subst}(iii)}{=}p\sum_iI(B^\circ_{\ell_i})\,\Inf_i(Z)\;\le\;9\sum_i(\delta_i+p)\,\Inf_i(Z)\\
&=9\bigl(I_{\mathcal T}(Z)+p\,I(Z)\bigr)\le9\cdot\frac{22}{n}=\frac{198}{n};
\end{align*}
the bound $I_{\mathcal T}(Z)+p\,I(Z)\le22/n$ is the end of the proof of Proposition~\ref{prop:V}.

\emph{Step 2: the function $Y$.} Let $Y(x)=V(x)-V(-x)$. By Lemma~\ref{lem:odd}, $Y$ is odd and increasing, $\delta_Y\le2\cdot2p=4p$ and
$I(Y)\le4I(V)$, and with Proposition~\ref{prop:real}
\[
\Var Y=\E Y^2\ge2\Var V=2\Var Z\ge2\,(1-e^{-2n})\ge2\,(1-e^{-2}).
\]
Hence
\begin{align*}
\delta_Y\,I(Y)&\le4p\cdot4\,I(V)=16\,p\,I(V)\le\frac{16\cdot198}{n}=\frac{3168}{n}\\
&\le\frac{1900}{n}\cdot2\,(1-e^{-2})\le\frac{1900}{n}\Var Y ,
\end{align*}
which is \eqref{eq:logD}.

\emph{Step 3: the number of coordinates.} Each $\ell_i$ is at most $2^n$, because $\delta_i\le1$. So by Lemma~\ref{lem:small}, with $\ln(2\cdot2^n)=(n+1)\ln2$, each of the $2n^2\,2^n$ coordinates of
$Z$ is replaced by at
most
\[
4\cdot2^{4n}\lceil3(n+1)\ln2\rceil+1\;\le\;4\cdot2^{4n}\cdot3(n+1)+1\;\le\;2^{4n}(12n+13)
\]
coordinates. Therefore
\[
D\le2n^2\,2^n\cdot2^{4n}(12n+13)=2^{5n}\cdot2n^2(12n+13)\le2^{5n}\cdot50n^3\le2^{12n},
\]
because $50n^3\le2^{7n}$ for $n\ge1$. So $\log_2D\le12n$ and $1900/n\le22800/\log_2D$.

Each
coordinate of $Z$ is replaced by at least one coordinate, so $D\ge2n^2\,2^n\ge2^n$.
\end{proof}

\subsection{An explicit number of coordinates for Theorem~\ref{thm:boolean}}

In place of the sign of a sum of copies of $Y$ we take the sign of the first copy whose absolute
value exceeds a threshold. For $t\ge0$ and $w\in\R$ let
\[
\tau_t(w)=\begin{cases}1&\text{if }w>\sqrt t,\\-1&\text{if }w<-\sqrt t,\\0&\text{otherwise.}\end{cases}
\]

\begin{lemma}\label{lem:threshold}
Let $Y$ and $Y'$ be bounded real random variables with $\E Y^2=\E Y'^2>0$ and
$\E[YY']=\gamma\,\E Y^2$. Let $\alpha(t)=\Pr(Y^2>t)$ and $\alpha_0=\E Y^2/(2\norm{Y}_\infty^2)$, where
$\norm{Y}_\infty$ is the essential supremum of $\abs Y$. There is a $t\ge0$ with
\begin{equation}\label{eq:threshold}
\alpha(t)\ge\alpha_0\qquad\text{and}\qquad
\Pr\bigl(\tau_t(Y)\ne\tau_t(Y')\bigr)\le4\sqrt{2(1-\gamma)}\;\alpha(t).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: two integrals.} We have $\int_0^\infty\alpha(t)\,dt=\E Y^2$.

For real $w,w'$ let
$\lambda(w,w')$ be the length of the set of $t\ge0$ with $\tau_t(w)\ne\tau_t(w')$. If $w$ and $w'$
are nonzero with the same sign, this set is the interval between $w^2$ and $w'^2$, and
$\lambda(w,w')=\abs{w^2-w'^2}=\abs{w-w'}\,(\abs w+\abs{w'})$. Otherwise it is contained in
$[0,\max(w^2,w'^2))$, and $\max(w^2,w'^2)\le(\abs w+\abs{w'})^2=\abs{w-w'}\,(\abs w+\abs{w'})$,
because then $\abs{w-w'}=\abs w+\abs{w'}$.
Therefore
\begin{align*}
\int_0^\infty\Pr\bigl(\tau_t(Y)\ne\tau_t(Y')\bigr)\,dt&=\E\,\lambda(Y,Y')
\le\E\bigl[\abs{Y-Y'}\,(\abs Y+\abs{Y'})\bigr]\\
&\le\bigl(\E(Y-Y')^2\bigr)^{1/2}\bigl(\E(\abs Y+\abs{Y'})^2\bigr)^{1/2}
\le2\sqrt{2(1-\gamma)}\;\E Y^2
\end{align*}
by the Cauchy--Schwarz inequality,
since $\E(Y-Y')^2=2(1-\gamma)\E Y^2$ and $\E(\abs Y+\abs{Y'})^2\le4\,\E Y^2$.

\emph{Step 2: the choice of $t$.} Let $M=\{t\ge0:\alpha(t)\ge\alpha_0\}$. Outside $M$ we have
$\alpha<\alpha_0$, and $\alpha(t)=0$ for
$t\ge\norm{Y}_\infty^2$. So the integral of $\alpha$ over the complement of $M$ is at most
$\alpha_0\norm{Y}_\infty^2=\tfrac12\E Y^2$. Since $\int_0^\infty\alpha(t)\,dt=\E Y^2$, this gives
$\int_M\alpha(t)\,dt\ge\tfrac12\E Y^2$, and
\begin{align*}
\int_M\Pr\bigl(\tau_t(Y)\ne\tau_t(Y')\bigr)\,dt&\le\int_0^\infty\Pr\bigl(\tau_t(Y)\ne\tau_t(Y')\bigr)\,dt
\by{Step 1}{\le}2\sqrt{2(1-\gamma)}\;\E Y^2\\
&\le4\sqrt{2(1-\gamma)}\int_M\alpha(t)\,dt .
\end{align*}

The set $M$ has positive length, because $\int_M\alpha(t)\,dt>0$ and $\alpha\le1$. If the second
inequality of \eqref{eq:threshold} failed at every $t\in M$, integrating over $M$ would contradict the
last display. So the second inequality of \eqref{eq:threshold} holds for some $t\in M$, and the
first holds at every $t\in M$.
\end{proof}

Step~1 of the last proof follows Trevisan's rounding for the smallest eigenvalue of a graph
\cite[proof of Lemma~3]{Trevisan}. The thresholds $\pm\sqrt t$, the average over $t$, the bound by
$\abs{w-w'}(\abs w+\abs{w'})$ and the use of the Cauchy--Schwarz inequality are his, with a
correlated pair of values of one function in place of the two ends of an edge.

\begin{theorem}\label{thm:explicit}
Let $0<\eps<1$, let $n\ge6$ be an integer with $2^n\ge7/\eps$, and let
$k=\lceil2^{20}\,2^n/(\eps^2n)\rceil$. There are an increasing odd function
$f\colon\cube{D}\to\{-1,1\}$ with $D\le\exp(6\cdot2^n)$ and an algorithm of revealment at most
$4\cdot2^{-n}$ that determines $f$, such that
\[
\sum_{1\le\abs{S}\le k}\widehat f(S)^2\;\ge\;1-\eps .
\]
\end{theorem}

\begin{proof}
Let $p=2^{-n}$, and let $Y\colon\cube{D_0}\to\R$, with $D_0\le2^{12n}$, be the function of
Proposition~\ref{prop:logD}; in the proof of that proposition $Y(x)=V(x)-V(-x)$ for an increasing
function $V\ge0$ with the law of $Z$. Let $\theta=e^{-1/k}$, let $(x,x')$ be $\theta$-correlated in $\cube{D_0}$
and let $\gamma=\E[Y(x)Y(x')]/\E Y^2$.

By the proof of Proposition~\ref{prop:logD},
$I(Y)\le4\,I(V)\le4\cdot198/(pn)=792/(pn)$ and $\E Y^2\ge2(1-e^{-2})$. As in the proof of
\eqref{eq:gamma}, Lemma~\ref{lem:noise}(i) gives
$2(1-\gamma)\,\E Y^2=\E(Y(x)-Y(x'))^2\le2\,I(Y)/k$. So
\begin{equation}\label{eq:gamma2}
1-\gamma\le\frac{I(Y)}{k\,\E Y^2}\le\frac{792}{2\,(1-e^{-2})\,kpn}\le\frac{458}{kpn}.
\end{equation}

\emph{Step 1: the function.} Let $t$ be given by Lemma~\ref{lem:threshold} for the variables $Y(x)$
and $Y(x')$, and put $\alpha=\alpha(t)$ and $m=\lceil\ln(1/p)/\alpha\rceil$.

Take points
$x^1,\dots,x^m\in\cube{D_0}$ and one further coordinate $\xi$. Let $f(x^1,\dots,x^m,\xi)$ be
$\tau_t(Y(x^c))$ for the first $c$ with $\tau_t(Y(x^c))\ne0$, and let it be $\xi$ if there is no such
$c$. Equivalently $f=v_1$, where $v_{m+1}=\xi$, and $v_c=\tau_t(Y(x^c))$ if this is not $0$ and
$v_c=v_{c+1}$ otherwise.

The value $v_c$ is an increasing function of $\tau_t(Y(x^c))\in\{-1,0,1\}$
and of $v_{c+1}\in\{-1,1\}$, and it changes sign when both do. Since $w\mapsto\tau_t(w)$ and $Y$ are
odd and increasing, $f$ is odd and increasing by induction.

\emph{Step 2: the algorithm.} The algorithm determines $Y(x^1),Y(x^2),\dots$ in this order by the
algorithm of Proposition~\ref{prop:logD} and stops at the first $c$ with $\tau_t(Y(x^c))\ne0$. If
there is none, it queries $\xi$. A coordinate of $x^c$ is queried with probability at most
$\delta_Y\le4p$, and $\xi$ with probability $(1-\alpha)^m\le e^{-\alpha m}\le p$.

\emph{Step 3: a correlated pair of inputs.} Let $\bigl((x^1,\dots,x^m,\xi),(x'^1,\dots,x'^m,\xi')\bigr)$
be $\theta$-correlated, and write $w_c=\tau_t(Y(x^c))$, $w'_c=\tau_t(Y(x'^c))$. If $f$ takes
different values at the two inputs, then either there is a $c$ with
$w_1=w'_1=\dots=w_{c-1}=w'_{c-1}=0$ and $w_c\ne w'_c$, or all $w_c$ and all
$w'_c$ are $0$. The
pairs $(w_c,w'_c)$ are independent and $\Pr(w_c=0)=1-\alpha$, so
\begin{align*}
\Pr(f\ne f')&\le\sum_{c=1}^m(1-\alpha)^{c-1}\Pr(w_1\ne w'_1)+(1-\alpha)^m\\
&\by{\eqref{eq:threshold}}{\le}\frac1\alpha\cdot4\sqrt{2(1-\gamma)}\;\alpha+p=4\sqrt{2(1-\gamma)}+p,
\end{align*}
where $f'$ is the value at the second input. Here the sum of $(1-\alpha)^{c-1}$ over $c\ge1$ is
$1/\alpha$, and $(1-\alpha)^m\le p$ by Step~2.

\emph{Step 4: the Fourier weights.} We combine Lemma~\ref{lem:noise}(ii), Step~3 and \eqref{eq:gamma2}:
\begin{align*}
\sum_{\abs{S}\ge k}\widehat f(S)^2&\by{Lemma~\ref{lem:noise}(ii)}{\le}\frac{2}{1-e^{-1}}\Pr(f\ne f')
\by{Step 3}{\le}\frac{2}{1-e^{-1}}\Bigl(4\sqrt{2(1-\gamma)}+p\Bigr)\\
&\by{\eqref{eq:gamma2}}{\le}\frac{2}{1-e^{-1}}\Bigl(4\sqrt{\frac{916}{kpn}}+p\Bigr)
<\frac{385}{\sqrt{kpn}}+3.2\,p\le\frac{385}{1024}\,\eps+\frac{3.2}{7}\,\eps<\eps .
\end{align*}
The first strict inequality holds because $\tfrac{2}{1-e^{-1}}<3.17$ and $3.17\cdot4\sqrt{916}<385$, and the
inequality after it because $kpn\ge2^{20}/\eps^2$ and $p\le\eps/7$.

Since $f$ is odd, $\widehat f(\emptyset)=0$, and
$\sum_S\widehat f(S)^2=1$. Therefore
$\sum_{1\le\abs S\le k}\widehat f(S)^2\ge1-\sum_{\abs S\ge k}\widehat f(S)^2\ge1-\eps$.

\emph{Step 5: the number of coordinates.} Let $h$, $N$ and $Z$ be as in Section~\ref{sec:real}. We
have $\norm{h}\ge\E h=1-(1-p)/n\ge1-1/n$, because $\E R=\sum_{r=1}^n\Pr(R\ge r)=1-p$. So
\[
\norm{Y}_\infty\le\max V=\max Z=\norm{h}^{-N}\le\Bigl(1-\frac1n\Bigr)^{-N}\le\exp\Bigl(\frac{N}{n-1}\Bigr)
\le\exp\bigl(2.4\cdot2^n\bigr),
\]
where $V$ is the function of the proof of Proposition~\ref{prop:logD}. We used $V\ge0$,
$-\ln(1-1/n)\le1/(n-1)$ and $N/(n-1)=2n\,2^n/(n-1)\le2.4\cdot2^n$ for $n\ge6$. Hence, by
\eqref{eq:threshold} and the definition of $\alpha_0$ in Lemma~\ref{lem:threshold},
\[
\alpha\ge\alpha_0=\frac{\E Y^2}{2\norm Y_\infty^2}\ge\frac{2\,(1-e^{-2})}{2\exp(4.8\cdot2^n)}=(1-e^{-2})\exp(-4.8\cdot2^n).
\]
Since $\ln2/(1-e^{-2})<0.81$, this bound gives
$n\ln2/\alpha+1\le0.81\,n\exp(4.8\cdot2^n)+1\le n\exp(4.8\cdot2^n)$.

With
$m=\lceil\ln(1/p)/\alpha\rceil\le n\ln2/\alpha+1$ and $D_0\le2^{12n}$,
\begin{align*}
D=mD_0+1&\le\Bigl(\frac{n\ln2}{\alpha}+1\Bigr)2^{12n}+1\le n\exp\bigl(4.8\cdot2^n\bigr)\,2^{12n}+1\\
&\le\exp\bigl(4.8\cdot2^n+12n\ln2+\ln n+1\bigr)\le\exp\bigl(6\cdot2^n\bigr),
\end{align*}
since the summand $1$ is at most $e-1$ times the term before it, and
$12n\ln2+\ln n+1\le1.2\cdot2^n$ for $n\ge6$.
\end{proof}

In Theorem~\ref{thm:explicit} the revealment $\delta$ is at most $4\cdot2^{-n}$, so
\[
k\delta\;\le\;\Bigl(\frac{2^{20}\,2^n}{\eps^2n}+1\Bigr)\,4\cdot2^{-n}=\frac{2^{22}}{\eps^2n}+4\cdot2^{-n}\;\le\;\frac{2^{23}}{\eps^2n}.
\]

Since $D\le\exp(6\cdot2^n)$, we have $\log_2\ln D\le n+\log_26\le n+3$. With $n\ge6$,
\[
n\;\ge\;\max\bigl(6,\log_2\ln D-3\bigr)\;\ge\;\tfrac23\log_2\ln D .
\]
So in terms of the number $D$ of coordinates,
$k\delta\le\tfrac32\cdot2^{23}/(\eps^2\log_2\ln D)\le2^{24}/(\eps^2\log_2\ln D)$. Hence for these
functions a factor in place of $(k+1)/2$ in \eqref{eq:box} has to be at least
$(1-\eps)\eps^2\log_2\ln D/2^{24}$. Since $(1-\eps)\eps^2\le\tfrac4{27}$, this number exceeds $1$ only
when $\log_2\ln D>27\cdot2^{22}$.

\section{A cube-root upper bound}\label{sec:upper}

Throughout this section $f\colon\cube{D}\to\R$, and $J$ is a random subset of $[D]$, defined together
with the uniform input $x$, with the following property: conditionally on $J$ and on the values
$x_i$, $i\in J$, the coordinates $x_i$, $i\notin J$, are independent and uniform. We call such a
$J$ a \emph{fresh set}. As before $\delta_i=\Pr(i\in J)$ and $\delta_S=\sum_{i\in S}\delta_i$.

The
set of coordinates queried by an algorithm is a fresh set: for a fixed seed, the event that the
algorithm queries exactly the set $K$ and sees the values $a$ depends on $x$ through $x_K=(x_i)_{i\in K}$ only. So,
given this event and the seed, the other coordinates are independent and uniform, and this stays true
when the seed is averaged out.

A fresh set $J$ \emph{determines} $f$ if $f(x)$ is a function of $J$ and of the values $x_i$,
$i\in J$. Schramm and Steif observe that their proof of \eqref{eq:SS} works for fresh sets that
determine $f$ \cite[p.~631]{SS}, and K\"ohler-Schindler and Steif call such a set
a local witness set for $f$ \cite[Section~2.2]{KS}.

O'Donnell, Saks, Schramm and Servedio remark that their Theorem~A.1 for antichains extends to
randomized partitions of the cube into subcubes \cite[Appendix~A]{OSSSlong}; the set of coordinates
that are fixed on the subcube that contains $x$ is then a fresh set.

We give the property of $J$ a
name of its own because, below, the set queried by an algorithm that is stopped early is fresh and
may leave $f$ undetermined.

A \emph{leaf} is a pair $\Lambda=(K,a)$ of a set $K\subseteq[D]$ and a point $a\in\cube{K}$ with
$\Pr(J=K,\ x_K=a)>0$; we write $\Pr(\Lambda)$ for this probability. For an algorithm with a seed,
runs with different seeds may end in the same leaf.

For a function $\psi$ on $\cube{D}$
we write $\psi_\Lambda$ for the function $x_{[D]\setminus K}\mapsto\psi(a,x_{[D]\setminus K})$ on
$\cube{[D]\setminus K}$.

Since $J$
is fresh,
\begin{equation}\label{eq:leaves}
\E[\varphi\psi]=\sum_\Lambda\Pr(\Lambda)\,\langle\varphi_\Lambda,\psi_\Lambda\rangle
\end{equation}
for all functions $\varphi,\psi$, where $\langle\cdot,\cdot\rangle$ and $\norm{\cdot}$ are the inner
product and the norm of the uniform measure on the cube of the coordinates outside $K$. For a complex
function $\varphi$ we put $\norm\varphi^2=\E\abs\varphi^2$.

\subsection{A Parseval identity on the leaves}

The proofs of this section follow the proof of \eqref{eq:SS} by Schramm and Steif
\cite[Section~2.2]{SS} in four points: the restriction of a function to a leaf, the identity
\eqref{eq:leaves}, the weight of the terms that a leaf leaves untouched, which gives the second line of
\eqref{eq:parseval} below, and the final pairing with $f$.

The phase $z$ of the next lemma and the
treatment of the leaves on which the sum of $1/\delta_i$ is large are added to the proof of Schramm
and Steif.

Let $\psi=\sum_S\widehat\psi(S)\chi_S$. On the leaf $\Lambda=(K,a)$ the restriction is
$\psi_\Lambda=\sum_S\widehat\psi(S)\,a^{S\cap K}\,\chi_{S\setminus K}$, where
$a^T=\prod_{i\in T}a_i$.

We sort the terms of $\psi_\Lambda$ by the number of coordinates of $S$ in $K$:
\begin{equation}\label{eq:parts}
\psi_\Lambda=\sum_{j\ge0}\psi^{(j)}_\Lambda,\qquad
\psi^{(j)}_\Lambda=\sum_{S:\ \abs{S\cap K}=j}\widehat\psi(S)\,a^{S\cap K}\,\chi_{S\setminus K}.
\end{equation}
The part $\psi^{(0)}_\Lambda=\sum_{S\cap K=\emptyset}\widehat\psi(S)\chi_S$ consists of the terms that
the leaf has left untouched.

\begin{lemma}\label{lem:phase}
Let $J$ be a fresh set and $\psi\colon\cube{D}\to\R$. For every complex number $z$ with
$\abs z=1$,
\begin{equation}\label{eq:phase}
\sum_\Lambda\Pr(\Lambda)\Bigl\lVert\sum_{j\ge0}z^j\psi^{(j)}_\Lambda\Bigr\rVert^2=\norm{\psi}^2 .
\end{equation}
Consequently
\begin{equation}\label{eq:parseval}
\begin{aligned}
\sum_{j\ge0}\ \sum_\Lambda\Pr(\Lambda)\bigl\lVert\psi^{(j)}_\Lambda\bigr\rVert^2&=\norm{\psi}^2,\\
\sum_{j\ge1}\ \sum_\Lambda\Pr(\Lambda)\bigl\lVert\psi^{(j)}_\Lambda\bigr\rVert^2
&=\sum_S\widehat\psi(S)^2\,\Pr(J\cap S\ne\emptyset)\;\le\;\sum_S\delta_S\,\widehat\psi(S)^2 .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Let $\psi^z=\sum_Sz^{\abs S}\widehat\psi(S)\chi_S$, a complex function with
$\E\abs{\psi^z}^2=\sum_S\widehat\psi(S)^2=\norm\psi^2$. Its restriction to the leaf $\Lambda$ is
\[
(\psi^z)_\Lambda=\sum_{T\subseteq[D]\setminus K}z^{\abs T}\Bigl[\,\sum_{S:\ S\setminus K=T}z^{\abs{S\cap K}}\,
\widehat\psi(S)\,a^{S\cap K}\Bigr]\chi_T ,
\]
and by \eqref{eq:parts} the bracket is the coefficient of $\chi_T$ in $\sum_jz^j\psi^{(j)}_\Lambda$. The factor
$z^{\abs T}$ has modulus $1$, so the two functions have the same norm on the leaf. Therefore
\[
\sum_\Lambda\Pr(\Lambda)\Bigl\lVert\sum_{j\ge0}z^j\psi^{(j)}_\Lambda\Bigr\rVert^2
=\sum_\Lambda\Pr(\Lambda)\bigl\lVert(\psi^z)_\Lambda\bigr\rVert^2
\by{\eqref{eq:leaves}}{=}\E\abs{\psi^z}^2=\norm\psi^2 ,
\]
where \eqref{eq:leaves} is applied to the real and to the imaginary part of $\psi^z$.

For $z=e^{\mathrm{i}\omega}$ we expand the square on each leaf:
\[
\Bigl\lVert\sum_{j\ge0}z^j\psi^{(j)}_\Lambda\Bigr\rVert^2
=\sum_{j,j'\ge0}e^{\mathrm{i}(j-j')\omega}\,\bigl\langle\psi^{(j)}_\Lambda,\psi^{(j')}_\Lambda\bigr\rangle .
\]
So the left side of \eqref{eq:phase} is a trigonometric polynomial in $\omega$, and the terms with
$j=j'$ give its constant term $\sum_j\sum_\Lambda\Pr(\Lambda)\lVert\psi^{(j)}_\Lambda\rVert^2$. By
\eqref{eq:phase} this polynomial does not depend on $\omega$, so it equals its constant term, which
is the first line of \eqref{eq:parseval}.

For the second line we compute the term $j=0$ of the first:
\[
\sum_\Lambda\Pr(\Lambda)\bigl\lVert\psi^{(0)}_\Lambda\bigr\rVert^2
=\sum_\Lambda\Pr(\Lambda)\sum_{S\cap K=\emptyset}\widehat\psi(S)^2=\sum_S\widehat\psi(S)^2\,\Pr(J\cap S=\emptyset).
\]
Subtracting this term from the first line, with $\norm\psi^2=\sum_S\widehat\psi(S)^2$, gives the
equality of the second line. The inequality holds because
$\Pr(J\cap S\ne\emptyset)\le\sum_{i\in S}\Pr(i\in J)=\delta_S$.
\end{proof}

When the sets $S$ with $\widehat\psi(S)\ne0$ form an antichain, the part $\psi^{(0)}_\Lambda$ is
orthogonal to the other parts on every leaf, because a set of an antichain is never of the form
$S\setminus K$ for another set $S$ of it. So
$\lVert\psi_\Lambda\rVert^2=\lVert\psi^{(0)}_\Lambda\rVert^2+\lVert\psi_\Lambda-\psi^{(0)}_\Lambda\rVert^2$
on every leaf, and
\begin{align*}
\sum_\Lambda\Pr(\Lambda)\bigl\lVert\psi_\Lambda-\psi^{(0)}_\Lambda\bigr\rVert^2
&\by{\eqref{eq:leaves}}{=}\norm\psi^2-\sum_\Lambda\Pr(\Lambda)\bigl\lVert\psi^{(0)}_\Lambda\bigr\rVert^2\\
&=\sum_S\widehat\psi(S)^2\,\Pr(J\cap S\ne\emptyset)\;\le\;\sum_S\delta_S\,\widehat\psi(S)^2 ,
\end{align*}
where the second equality was shown at the end of the proof of Lemma~\ref{lem:phase}. This chain is the computation in the proofs of \eqref{eq:SS} \cite[Section~2.2]{SS} and of the inequality
of O'Donnell, Saks, Schramm and Servedio for antichains \cite[Theorem~A.1]{OSSSlong}.

For general
families two parts on a leaf can have a nonzero inner product. The first line of
\eqref{eq:parseval} says that on average over the leaves the squared norms of the parts still add up
to $\norm\psi^2$; its proof averages over the phase $z$. Going back from the sum of the squared norms
to the norm of $\psi_\Lambda-\psi^{(0)}_\Lambda$ costs a factor equal to the number of parts, the
factor $b$ in \eqref{eq:good} below.

\subsection{The bound for algorithms}

The number $\delta_S$ is the mean number of coordinates of $S$ that are queried.

\begin{theorem}\label{thm:upper-tree}
Let $f\colon\cube{D}\to\R$ be determined by an algorithm $\mathcal A$, and let $d$ be the number of
coordinates $i$ with $\delta_i>0$. For every $u>0$,
\begin{equation}\label{eq:upper}
\sum_{S\ne\emptyset:\ \delta_S\le u}\widehat f(S)^2\;\le\;4\,d^{1/3}\,u\,\Var f .
\end{equation}
\end{theorem}

\begin{proof}
Suppose that $\delta_i=0$ for some $i$. The cube is finite, so for almost every seed no coordinate
with $\delta_i=0$ is queried on any input. We discard the other seeds; no probability changes. For a
remaining seed two inputs that differ only in a coordinate $i$ with $\delta_i=0$ agree on the
coordinates queried, so $f$ takes the same value at both. Hence $f$ does not depend on $x_i$, and
$\widehat f(S)=0$ for every $S$ that contains $i$.

We remove the coordinates with $\delta_i=0$ and assume
$\delta_i>0$ for all $i\in[D]$, so that $D=d$. If $d=0$ both sides of \eqref{eq:upper} vanish.

Let
\[
\psi=\sum_{S\ne\emptyset:\ \delta_S\le u}\widehat f(S)\chi_S ,\qquad \tilde f=f-\E f ,
\]
so that $\norm\psi^2=\E[\tilde f\psi]$ is the left side of \eqref{eq:upper} and $\norm{\tilde f}^2=\Var f$.
Let $b\ge1$ be an integer.

\emph{Step 1: the stopped algorithm.} Let $\mathcal A_b$ run $\mathcal A$ with one change. Each
time $\mathcal A$ is about to query a coordinate $i$ that it has not queried before, $\mathcal A_b$
first adds $1/\delta_i$ to the sum of $1/\delta_{i'}$ over the coordinates $i'$ queried so far. If the
result is at least $(b+1)^2/u$, $\mathcal A_b$ stops without making the query.

Let $J'\subseteq J$ be the set queried by $\mathcal A_b$. The set $J'$ is fresh, because $\mathcal A_b$ is an algorithm.

In the rest of the proof
the leaves $\Lambda=(K,a)$, their probabilities and the parts $\psi^{(j)}_\Lambda$ are those of $J'$,
while the numbers $\delta_i$ are those of $\mathcal A$.

\emph{Step 2: at most $b$ coordinates of $S$ on a leaf.} By the rule of Step~1, on every leaf
$\sum_{i\in K}1/\delta_i<(b+1)^2/u$. For $S$ with $\delta_S\le u$ the Cauchy--Schwarz inequality gives
\[
\abs{S\cap K}^2\le\Bigl(\sum_{i\in S\cap K}\delta_i\Bigr)\Bigl(\sum_{i\in S\cap K}\frac1{\delta_i}\Bigr)
<u\cdot\frac{(b+1)^2}{u},
\]
so $\abs{S\cap K}\le b$. Hence $\psi^{(j)}_\Lambda=0$ for $j>b$, and
\begin{equation}\label{eq:good}
\begin{aligned}
\sum_\Lambda\Pr(\Lambda)\bigl\lVert\psi_\Lambda-\psi^{(0)}_\Lambda\bigr\rVert^2
&=\sum_\Lambda\Pr(\Lambda)\Bigl\lVert\sum_{j=1}^b\psi^{(j)}_\Lambda\Bigr\rVert^2
\le b\sum_{j=1}^b\sum_\Lambda\Pr(\Lambda)\bigl\lVert\psi^{(j)}_\Lambda\bigr\rVert^2\\
&\by{\eqref{eq:parseval}}{\le}b\sum_S\delta_S\,\widehat\psi(S)^2\le b\,u\,\norm\psi^2 .
\end{aligned}
\end{equation}
The first inequality is $\lVert\varphi_1+\dots+\varphi_b\rVert^2\le b\,(\lVert\varphi_1\rVert^2+\dots+\lVert\varphi_b\rVert^2)$, an instance of the Cauchy--Schwarz inequality. In the second, the second line of \eqref{eq:parseval} is applied to $J'$, and $\Pr(J'\cap S\ne\emptyset)\le\Pr(J\cap S\ne\emptyset)\le\delta_S$. The third holds because $\widehat\psi(S)\ne0$ only if $\delta_S\le u$.

\emph{Step 3: the probability that the algorithm is stopped.} The sums of $1/\delta_i$ grow along a run,
so $\mathcal A_b$ stops early exactly when $\sum_{i\in J}1/\delta_i\ge(b+1)^2/u$. Since
$\E\sum_{i\in J}1/\delta_i=\sum_i\delta_i/\delta_i=d$, Markov's inequality bounds the probability
$\beta$ of this event:
\begin{equation}\label{eq:beta}
\beta\le\frac{d\,u}{(b+1)^2}.
\end{equation}

\emph{Step 4: the pairing.} By \eqref{eq:leaves},
\[
\norm\psi^2=\E[\tilde f\psi]=\sum_\Lambda\Pr(\Lambda)\bigl\langle\tilde f_\Lambda,\psi_\Lambda-\psi^{(0)}_\Lambda\bigr\rangle
+\sum_\Lambda\Pr(\Lambda)\bigl\langle\tilde f_\Lambda,\psi^{(0)}_\Lambda\bigr\rangle .
\]

By the Cauchy--Schwarz inequality, first on each leaf and then for the sum over the leaves,
\begin{align*}
\sum_\Lambda\Pr(\Lambda)\bigl\langle\tilde f_\Lambda,\psi_\Lambda-\psi^{(0)}_\Lambda\bigr\rangle
&\le\Bigl(\sum_\Lambda\Pr(\Lambda)\lVert\tilde f_\Lambda\rVert^2\Bigr)^{1/2}
\Bigl(\sum_\Lambda\Pr(\Lambda)\bigl\lVert\psi_\Lambda-\psi^{(0)}_\Lambda\bigr\rVert^2\Bigr)^{1/2}\\
&\by{\eqref{eq:good}}{\le}\norm{\tilde f}\,\sqrt{bu}\,\norm\psi ,
\end{align*}
where the first factor is $\norm{\tilde f}$ by \eqref{eq:leaves}.

For the second sum, let $\mathcal E$ be the set of leaves
$\Lambda$ on which $\tilde f_\Lambda$ is not constant. A leaf outside $\mathcal E$ contributes $0$,
because $\psi^{(0)}_\Lambda$ has mean zero: $\widehat\psi(\emptyset)=0$.

Let $\Lambda=(K,a)$ be a
leaf in which some run of $\mathcal A_b$ that is not stopped early ends, say the run with a certain
seed on an input $x$ with $x_K=a$. This run is a complete run of $\mathcal A$ that queries exactly $K$, and $\mathcal A$
determines $f$ for every input and every seed. So $f$ equals $f(x)$ at every input that agrees with
$x$ on $K$, and $\tilde f_\Lambda$ is constant, whatever the other runs that end in $\Lambda$ do.
Hence every run that ends in a leaf of $\mathcal E$ was stopped early, and
$\sum_{\Lambda\in\mathcal E}\Pr(\Lambda)\le\beta$.

On every leaf
$\lVert\psi^{(0)}_\Lambda\rVert^2=\sum_{S\cap K=\emptyset}\widehat\psi(S)^2\le\norm\psi^2$. Therefore
\[
\sum_{\Lambda\in\mathcal E}\Pr(\Lambda)\bigl\langle\tilde f_\Lambda,\psi^{(0)}_\Lambda\bigr\rangle
\le\norm\psi\sum_{\Lambda\in\mathcal E}\Pr(\Lambda)\lVert\tilde f_\Lambda\rVert
\le\norm\psi\,\sqrt\beta\,\Bigl(\sum_\Lambda\Pr(\Lambda)\lVert\tilde f_\Lambda\rVert^2\Bigr)^{1/2}
\by{\eqref{eq:leaves}}{=}\norm\psi\,\sqrt\beta\,\norm{\tilde f}.
\]
The second inequality is the Cauchy--Schwarz inequality for the sum over $\mathcal E$, whose leaves
have total probability at most $\beta$. Schramm and Steif bound the same pairing in a similar way for an algorithm that leaves $f$
undetermined on some inputs \cite[(2.4) and (2.5)]{SS}.

Adding the bounds for the two sums gives
$\norm\psi^2\le\norm{\tilde f}\,\norm\psi\,\bigl(\sqrt{bu}+\sqrt\beta\bigr)$. We divide by $\norm\psi$
(for $\norm\psi=0$ the next display holds as it stands) and insert the bound $\sqrt\beta\le\sqrt{du}/(b+1)$ of \eqref{eq:beta}:
\begin{equation}\label{eq:two-terms}
\norm\psi\le\norm{\tilde f}\,\sqrt u\,\Bigl(\sqrt b+\frac{\sqrt d}{b+1}\Bigr).
\end{equation}

\emph{Step 5: the choice of $b$.} Let $b=\lceil d^{1/3}\rceil$ and $\zeta=1/d^{1/3}\in(0,1]$. Then
$b\le d^{1/3}(1+\zeta)$ and $b+1\ge d^{1/3}(1+\zeta)$, so
\[
\sqrt b+\frac{\sqrt d}{b+1}\le d^{1/6}\Bigl(\sqrt{1+\zeta}+\frac1{1+\zeta}\Bigr)
\le d^{1/6}\Bigl(1+\frac\zeta2+1-\frac{\zeta}{1+\zeta}\Bigr)\le2\,d^{1/6},
\]
because $\sqrt{1+\zeta}\le1+\zeta/2$ and $\zeta/(1+\zeta)\ge\zeta/2$ for $\zeta\le1$. With this bound, squaring \eqref{eq:two-terms} gives
$\norm\psi^2\le4\,d^{1/3}\,u\,\norm{\tilde f}^2$, which is \eqref{eq:upper}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Let $\mathcal A$ be the algorithm of the theorem. If $d=0$ then $f$ is constant, by the first
paragraph of the proof of Theorem~\ref{thm:upper-tree}, and all terms vanish.

Let $d\ge1$, so that $\delta>0$. If $\abs S\le k$ then $\delta_S\le k\delta$, so
\[
\sum_{1\le\abs S\le k}\widehat f(S)^2\;\le\sum_{S\ne\emptyset:\ \delta_S\le k\delta}\widehat f(S)^2
\by{\eqref{eq:upper}}{\le}4\,d^{1/3}\,k\,\delta\,\Var f ,
\]
which is \eqref{eq:cum-upper}; here \eqref{eq:upper} is used with $u=k\delta$.

For \eqref{eq:var-upper} take $u=1/(8d^{1/3})$. By
\eqref{eq:upper} the nonempty sets with $\delta_S\le u$ carry at most $4\,d^{1/3}\,u\,\Var f=\tfrac12\Var f$. The
other nonempty sets carry the rest of $\Var f=\sum_{S\ne\emptyset}\widehat f(S)^2$, and each of them has $\delta_S/u>1$. So
\[
\tfrac12\Var f\le\sum_{S:\ \delta_S>u}\widehat f(S)^2\le\frac1u\sum_S\delta_S\,\widehat f(S)^2
\by{\eqref{eq:weighted}}{=}8\,d^{1/3}\,I_{\mathcal A}(f),
\]
and multiplying by $2$ gives \eqref{eq:var-upper}.
\end{proof}

\begin{proposition}\label{prop:range}
Let $f$, $\delta$, $d$ and $k$ be as in Theorem~\ref{thm:upper}, and let $\Var f>0$.
\begin{enumerate}
\item[\textup{(i)}] The left side of \eqref{eq:cum-upper} is at most $\Var f$ and at most the right
side of \eqref{eq:box}. The right side of \eqref{eq:cum-upper} is smaller than both of these bounds
exactly when
\[
8\,d^{1/3}-1<k<\frac{1}{4\,d^{1/3}\,\delta}.
\]
\item[\textup{(ii)}] If some $k$ lies in this range, then $\delta<1/(28\,d^{2/3})$, and
$\Pr(f(x)\ne f(x'))<d^{-1/3}/784$ for independent uniform inputs $x$ and $x'$.
\item[\textup{(iii)}] If $f$ is a balanced Boolean function, then no $k$ lies in this range.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i).} Since $\Var f>0$, the function $f$ is not constant, so $d\ge1$ and $\delta>0$. The left
side of \eqref{eq:cum-upper} is at most $\sum_{S\ne\emptyset}\widehat f(S)^2=\Var f$, and at most the right side of
\eqref{eq:box} by \eqref{eq:box}.

Since $\delta\,\Var f>0$, the right side of \eqref{eq:cum-upper} is smaller than $\Var f$
exactly when $4\,d^{1/3}\,k\,\delta<1$, that is, $k<1/(4d^{1/3}\delta)$. It is smaller than the right side of \eqref{eq:box} exactly when
$4d^{1/3}<(k+1)/2$, that is, $k>8\,d^{1/3}-1$.

\emph{(ii).} If $k$ lies in the range, then the two ends of the range satisfy, with $d^{1/3}\ge1$,
\[
7\,d^{1/3}\;\le\;8\,d^{1/3}-1\;<\;\frac{1}{4\,d^{1/3}\,\delta},\qquad\text{so that}\qquad\delta<\frac{1}{28\,d^{2/3}}.
\]

The rest is an argument of Benjamini, Schramm and Wilson
\cite[Section~3]{BSW}. Run the algorithm with independent seeds on two independent inputs $x$ and
$x'$. The runs are independent, so coordinate $i$ is queried by the first run and by the second with
probability $\delta_i^2$, and the two runs query a common coordinate with probability at most
$\sum_i\delta_i^2\le d\,\delta^2$.

If the two runs query no common coordinate, let $x''$ be the input that agrees with $x$
on the coordinates queried by the first run and with $x'$ elsewhere. Then $x''$ agrees with $x'$ on
the coordinates queried by the second run. Since the algorithm determines $f$, we get
$f(x'')=f(x)$ and $f(x'')=f(x')$, so $f(x)=f(x')$. Hence
\[
\Pr\bigl(f(x)\ne f(x')\bigr)\le d\,\delta^2<\frac{d}{28^2\,d^{4/3}}=\frac{d^{-1/3}}{784}.
\]

\emph{(iii).} For a balanced Boolean function the values $f(x)$ and $f(x')$ are independent uniform signs, so $\Pr(f(x)\ne f(x'))=\tfrac12$, which is larger than
$d^{-1/3}/784$. So by (ii) no $k$ lies in the range.
\end{proof}

Three of the earlier factors of the Introduction, the largest number of queries, the number of values
of $f$ and the degree of $f$, all exceed the factor $16\,d^{1/3}$ of \eqref{eq:var-upper} for the
function $Z$ of Section~\ref{sec:real}, a product over $N=2n\,2^n$ blocks, when $n\ge3$, and so for the function
of Theorem~\ref{thm:real}, which is a positive multiple of $Z$.

Every coordinate of $Z$ has $\delta_i>0$
by \eqref{eq:delta-exact}, so $d=2n^2\,2^n\ge144$, and $d>16\,d^{1/3}$ because $d>64$. The tree
$\mathcal T$ makes up to $d$ queries.

The degree of $Z$ is $d$. The number $R(y)$ counts the $r\in\{1,\dots,n\}$ with
$y_{n-r+1}=\dots=y_n=-1$. For $r<n$ this event does not involve $y_1$, so it is uncorrelated with
$y_1\cdots y_n$; for $r=n$ it has probability $2^{-n}$, and $y_1\cdots y_n=(-1)^n$ on it. Hence the
monomial $y_1\cdots y_n$ has in $h$ the coefficient
\[
\E\bigl[h(y)\,y_1\cdots y_n\bigr]=-\frac1n\,\E\bigl[R(y)\,y_1\cdots y_n\bigr]=\frac{(-1)^{n+1}}{n\,2^n}\ne0 ,
\]
and the coefficient in $Z$ of the product of all $d$ coordinates is the $N$th power of this number
divided by $\norm h^{N}$.

The function $Z$ takes at least $\tfrac12(N+1)(N+2)$ values, and this number exceeds $d=nN$ because
$N+2\ge2n$. For $n\ge3$ the number $n\,h(y)=n-R(y)$ takes each of the values $1$, $2$ and $3$, and $Z$
is a positive constant times the product of the $N$ numbers $n-R(x^c)$. The products of $N$ factors from $\{1,2,3\}$ are distinct for
distinct numbers of factors $2$ and $3$, and there are $\tfrac12(N+1)(N+2)$ pairs of such numbers.

The three factors of~\cite{OMR} exceed $16\,d^{1/3}$ for $Z$ and $\mathcal T$ when $n\ge4$. The largest
number of queries of $\mathcal T$ is $H=d$ and its revealment is $1$, so two of the factors are
$6\sqrt{d-1}$ and $8d$, and $8d>16\,d^{1/3}$ because $d^{2/3}>2$.

The inequality
$6\sqrt{d-1}>16\,d^{1/3}$ is $36^3(d-1)^3>256^3d^2$. The ratio $(d-1)^3/d^2$ increases with $d$, and
$36^3\cdot362^3>256^3\cdot363^2$ while $36^3\cdot361^3<256^3\cdot362^2$, so the inequality holds exactly
for $d\ge363$. For $n\ge4$ we have $d\ge512$. For $n=3$ we have $d=144$ and
$6\sqrt{143}<72<83<16\cdot144^{1/3}$, so there the factor $6\sqrt{H-1}$ is smaller than $16\,d^{1/3}$.

For the factor $8\sum_i\delta_i$ we use $\delta_{(c,j)}\ge(1-p)^{c-1}q_j$, from \eqref{eq:delta-exact},
and $\sum_{j=1}^nq_j=2-2^{1-n}$. They give
\[
\sum_i\delta_i\;\ge\;\sum_{c=1}^N(1-p)^{c-1}\bigl(2-2^{1-n}\bigr)=\frac{1-(1-p)^N}{p}\,\bigl(2-2^{1-n}\bigr)
\;\ge\;\bigl(1-e^{-2n}\bigr)\bigl(2^{n+1}-2\bigr),
\]
because $(1-p)^N\le e^{-2n}$ and $1/p=2^n$. For $n\ge3$ the right side is more than $1.73\cdot2^n$,
because $2^{n+1}-2\ge1.75\cdot2^n$ and $1-e^{-2n}\ge1-e^{-6}>0.99$. Also $2n^2\le4^n/3$ for $n\ge3$, by
induction on $n$, so $d=2n^2\,2^n\le8^n/3$ and $d^{1/3}<0.7\cdot2^n$. Hence
$8\sum_i\delta_i>13.8\cdot2^n>16\,d^{1/3}$ for $n\ge3$.

\subsection{The bound for fresh sets}

The stopped algorithm $\mathcal A_b$ in the proof of Theorem~\ref{thm:upper-tree} uses the order of the
queries, and a fresh set has no such order. For the leaves on which the sum of $1/\delta_i$ is large the proof below
applies the kernel of de la Vall\'ee Poussin to the phase of Lemma~\ref{lem:phase}.

\begin{theorem}\label{thm:upper-fresh}
Let $f\colon\cube{D}\to\R$, let $J$ be a fresh set that determines $f$, and let $d$ be the number of
coordinates $i$ with $\delta_i=\Pr(i\in J)>0$. Then, for every $u>0$,
\[
\sum_{S\ne\emptyset:\ \delta_S\le u}\widehat f(S)^2\;\le\;30\,d^{1/3}\,u\,\Var f
\qquad\text{and}\qquad
\Var f\;\le\;120\,d^{1/3}\sum_i\delta_i\,\Inf_i(f).
\]
\end{theorem}

\begin{proof}
Let $\tilde f=f-\E f$. A leaf $\Lambda=(K,a)$ has positive probability, and on the event
$\{J=K,\ x_K=a\}$ the other coordinates are uniform because $J$ is fresh. So every point
$(a,x_{[D]\setminus K})$ occurs on this event. Since $J$ determines $f$, the function
$\tilde f_\Lambda$ is constant.

A coordinate $i$ with $\delta_i=0$ belongs to the set $K$ of no leaf, and every
input lies in a leaf, so $f$ does not depend on $x_i$. We remove these coordinates; the set $J$
contains none of them and is a fresh set on the smaller cube. So we assume $\delta_i>0$ for all $i$.

If $d=0$ then $f$ is constant and the two inequalities read $0\le0$. Let $d\ge1$.

As in the proof of Theorem~\ref{thm:upper-tree} we let
$\psi=\sum_{S\ne\emptyset:\ \delta_S\le u}\widehat f(S)\chi_S$, so that $\norm\psi^2=\E[\tilde f\psi]$ is
the left side of the first inequality. Let $b\ge1$ be an integer.

Call a leaf
$\Lambda=(K,a)$ \emph{long} if $\sum_{i\in K}1/\delta_i\ge(b+1)^2/u$. On a leaf that is not long, the
Cauchy--Schwarz inequality of Step~2 of the proof of Theorem~\ref{thm:upper-tree} gives $\abs{S\cap K}\le b$ for every $S$ with
$\delta_S\le u$, so $\psi^{(j)}_\Lambda=0$ for $j>b$. As in Step~3 of that proof,
$\E\sum_{i\in J}1/\delta_i=d$, and Markov's inequality gives
$\beta=\sum_{\Lambda\text{ long}}\Pr(\Lambda)\le du/(b+1)^2$.

\emph{Step 1: a trigonometric polynomial of degree at most $b$.} For $z=e^{\mathrm{i}\omega}$ let
\[
Q(\omega)=\sum_{\Lambda\text{ long}}\Pr(\Lambda)\Bigl\lVert\sum_{j\ge0}z^j\psi^{(j)}_\Lambda\Bigr\rVert^2 .
\]

On a leaf that is not long the sum over $j$ ends at $j=b$. So by \eqref{eq:phase}
\[
Q(\omega)=\norm\psi^2-\sum_{\Lambda\text{ not long}}\Pr(\Lambda)
\Bigl\lVert\sum_{j=0}^bz^j\psi^{(j)}_\Lambda\Bigr\rVert^2 .
\]
Each square on the right is a sum of terms
$e^{\mathrm{i}(j-j')\omega}\langle\psi^{(j)}_\Lambda,\psi^{(j')}_\Lambda\rangle$ with $0\le j,j'\le b$. So $Q$ is a nonnegative trigonometric polynomial of
degree at most $b$, although on a long leaf the sum over $j$ may have more than $b+1$ terms.

\emph{Step 2: a kernel.} For an integer $r\ge1$ let
$F_r(\omega)=\sum_{\abs l<r}(1-\abs l/r)\,e^{\mathrm{i}l\omega}=\frac1r\abs{\sum_{l=0}^{r-1}e^{\mathrm{i}l\omega}}^2$
be the Fej\'er kernel and $L_r=2F_{2r}-F_r$ the kernel of de la Vall\'ee Poussin \cite[Chapter~I, Section~2]{Kat}. The
Fourier coefficients of $L_r$ of order $\abs l\le r$ are equal to $1$, because
$2\,(1-\abs l/(2r))-(1-\abs l/r)=1$.

We have
$\sum_{l=0}^{2r-1}e^{\mathrm{i}l\omega}=(1+e^{\mathrm{i}r\omega})\sum_{l=0}^{r-1}e^{\mathrm{i}l\omega}$ and
$\abs{1+e^{\mathrm{i}r\omega}}^2=4\cos^2(r\omega/2)$, so $F_{2r}=2\cos^2(r\omega/2)\,F_r$. Since
$0\le F_r\le r$,
\[
L_r\le2F_{2r},\qquad L_r=\bigl(4\cos^2(r\omega/2)-1\bigr)F_r\le3r .
\]

Take $r=b$. Since $Q$ has degree at most $b$, the mean of $L_bQ$ is the sum of the Fourier
coefficients of $Q$, which is $Q(0)$. Let $L_b^+$ be the positive part of $L_b$. Since $Q\ge0$,
\[
Q(0)=\frac1{2\pi}\int_0^{2\pi}L_bQ\,d\omega\;\le\;\frac1{2\pi}\int_0^{2\pi}L_b^+Q\,d\omega .
\]

The two bounds for $L_r$ displayed above, with $r=b$, give
\[
\frac1{2\pi}\int_0^{2\pi}L_b^+\,d\omega\;\le\;\frac1{2\pi}\int_0^{2\pi}2F_{2b}\,d\omega=2\qquad\text{and}\qquad L_b^+\le3b .
\]

\emph{Step 3: the long leaves.} For every $\omega$, by the inequality
$\lVert\varphi+\varphi'\rVert^2\le2\lVert\varphi\rVert^2+2\lVert\varphi'\rVert^2$ for two functions and $\lVert\psi^{(0)}_\Lambda\rVert\le\norm\psi$,
\begin{align*}
Q(\omega)&\le\sum_{\Lambda\text{ long}}\Pr(\Lambda)\Bigl(2\,\bigl\lVert\psi^{(0)}_\Lambda\bigr\rVert^2
+2\,\Bigl\lVert\sum_{j\ge1}z^j\psi^{(j)}_\Lambda\Bigr\rVert^2\Bigr)\\
&\le2\beta\norm\psi^2+2\sum_\Lambda\Pr(\Lambda)\Bigl\lVert\sum_{j\ge1}z^j\psi^{(j)}_\Lambda\Bigr\rVert^2 ;
\end{align*}
in the second line the last sum runs over all leaves.

The mean over $\omega$ of the last sum is
$\sum_{j\ge1}\sum_\Lambda\Pr(\Lambda)\lVert\psi^{(j)}_\Lambda\rVert^2$, because in the expanded square the
terms with $j\ne j'$ have mean zero. By the second line of \eqref{eq:parseval} this mean is at most
$\sum_S\delta_S\,\widehat\psi(S)^2\le u\norm\psi^2$.

We insert the bound for $Q(\omega)$ in the integral of Step~2. The first term is a constant, and it is multiplied
by the mean of $L_b^+$, which is at most $2$. Of the last sum only the mean over $\omega$ is known,
so we bound $L_b^+$ by its supremum, which is at most $3b$:
\begin{equation}\label{eq:long}
\begin{aligned}
\sum_{\Lambda\text{ long}}\Pr(\Lambda)\lVert\psi_\Lambda\rVert^2=Q(0)
&\le\frac1{2\pi}\int_0^{2\pi}L_b^+\,Q\,d\omega
\le2\cdot2\beta\norm\psi^2+3b\cdot2u\norm\psi^2\\
&=\bigl(4\beta+6bu\bigr)\norm\psi^2 .
\end{aligned}
\end{equation}

\emph{Step 4: the pairing.} On every leaf $\tilde f_\Lambda$ is constant and $\psi^{(0)}_\Lambda$ has mean
zero, so $\langle\tilde f_\Lambda,\psi_\Lambda\rangle=\langle\tilde f_\Lambda,\psi_\Lambda-\psi^{(0)}_\Lambda\rangle$.

On the leaves that are not long we use the second form of the pairing. On such a leaf
$\psi_\Lambda-\psi^{(0)}_\Lambda=\sum_{j=1}^b\psi^{(j)}_\Lambda$, so, as in \eqref{eq:good},
\begin{align*}
\sum_{\Lambda\text{ not long}}\Pr(\Lambda)\bigl\lVert\psi_\Lambda-\psi^{(0)}_\Lambda\bigr\rVert^2
&\le b\sum_{j=1}^b\ \sum_{\Lambda\text{ not long}}\Pr(\Lambda)\bigl\lVert\psi^{(j)}_\Lambda\bigr\rVert^2
\le b\sum_{j\ge1}\ \sum_{\Lambda}\Pr(\Lambda)\bigl\lVert\psi^{(j)}_\Lambda\bigr\rVert^2\\
&\by{\eqref{eq:parseval}}{\le}b\sum_S\delta_S\,\widehat\psi(S)^2\le b\,u\,\norm\psi^2 .
\end{align*}
The second inequality adds the terms of the long leaves and of $j>b$, which are nonnegative.

On the long leaves we use the first form, with \eqref{eq:long}. The Cauchy--Schwarz inequality, used
for each of the two groups of leaves as in Step~4 of the proof of Theorem~\ref{thm:upper-tree}, gives
\begin{align*}
\norm\psi^2&\by{\eqref{eq:leaves}}{=}\sum_\Lambda\Pr(\Lambda)\langle\tilde f_\Lambda,\psi_\Lambda\rangle\\
&\le\norm{\tilde f}\Bigl(\sum_{\Lambda\text{ not long}}\Pr(\Lambda)\bigl\lVert\psi_\Lambda-\psi^{(0)}_\Lambda\bigr\rVert^2\Bigr)^{1/2}
+\norm{\tilde f}\Bigl(\sum_{\Lambda\text{ long}}\Pr(\Lambda)\lVert\psi_\Lambda\rVert^2\Bigr)^{1/2}\\
&\le\norm{\tilde f}\,\norm\psi\,\Bigl(\sqrt{bu}+\sqrt{4\beta+6bu}\Bigr).
\end{align*}

\emph{Step 5: the choice of $b$.} Let $b=\lceil d^{1/3}\rceil$. Then $b\le d^{1/3}+1\le2d^{1/3}$ and $\beta\le du/(b+1)^2\le du/d^{2/3}=d^{1/3}u$, so
\[
\sqrt{bu}+\sqrt{4\beta+6bu}\;\le\;\sqrt{2\,d^{1/3}u}+\sqrt{4\,d^{1/3}u+12\,d^{1/3}u}=\bigl(\sqrt2+4\bigr)\sqrt{d^{1/3}u}.
\]
Hence $\norm\psi\le\norm{\tilde f}\sqrt{d^{1/3}u}\,(\sqrt2+4)$, and $(\sqrt2+4)^2=18+8\sqrt2<30$. Squaring
gives the first inequality of the theorem.

The second
inequality follows as in the proof of Theorem~\ref{thm:upper}, with $u=1/(60\,d^{1/3})$, for which $30\,d^{1/3}u=\tfrac12$.
\end{proof}

With $u=k\delta$ and $\delta=\max_i\delta_i$, the first inequality of Theorem~\ref{thm:upper-fresh}
bounds the weight of $f$ on the degrees $1$ to $k$ by $30\,d^{1/3}\,k\,\delta\Var f$.

\section{Open questions}\label{sec:questions}

For real functions on $\cube{D}$ determined by an algorithm, the least constant $\Phi(D)$ in
$\Var f\le\Phi(D)\sum_i\delta_i\Inf_i(f)$ satisfies $\Phi(D)\le16\,D^{1/3}$ for every $D$, by
Theorem~\ref{thm:upper}, and $\Phi(D)\ge\tfrac1{36}\log_2D$ for $D=2n^2\,2^n$, by
Theorem~\ref{thm:real}. The inequalities stated in \cite[Theorem~1]{OMR}, with the factor
$6\sqrt{H-1}$ of the Introduction and $H\le D$ (for $H\le2$ that theorem also states the inequality with the constant $1$), would give $\Phi(D)\le6\sqrt{D-1}$ for $D\ge2$, the
smaller of the two upper bounds for $2\le D\le362$. These bounds leave the order of $\Phi(D)$ open.

For $0<\delta\le1$ let $k(\delta)$ be the least $k$ such that some balanced Boolean function $f$,
determined by an algorithm of revealment at most $\delta$, has
$\sum_{1\le\abs S\le k}\widehat f(S)^2\ge\tfrac12$. By \eqref{eq:box} with $\Var f=1$, such a function has
$\tfrac12\le\tfrac12k(k+1)\,\delta<\tfrac12(k+1)^2\delta$, so $k(\delta)>\delta^{-1/2}-1$.

With the factor from the bounds of Ji \cite[Section~4.2]{Ji} the same argument gives
\[
\tfrac12\le\bigl(\tfrac{9}{20}k(k+1)+\tfrac{1}{10}\bigr)\delta,\qquad\text{that is}\qquad(3k+1)(3k+2)\ge\frac{10}{\delta} .
\]
So $k(\delta)\ge\bigl(\sqrt{1+40/\delta}-3\bigr)/6$, a larger bound of the same order $\delta^{-1/2}$.

Theorem~\ref{thm:boolean}, with $\eps=\tfrac12$ and $n=\lceil\log_2(6/\delta)\rceil$, gives a function with
$6\cdot2^{-n}\le\delta$ and $k=\lceil576\cdot2^n/n\rceil$. Here $2^n<12/\delta$ and $n\ge\log_2(1/\delta)$, so for $\delta\le\tfrac12$
\[
k(\delta)\;\le\;\frac{576\cdot2^n}{n}+1\;<\;\frac{6912}{\delta\log_2(1/\delta)}+1\;\le\;\frac{7000}{\delta\log_2(1/\delta)},
\]
because $\delta\log_2(1/\delta)\le1$.

A function with at least half of its weight on the sets of a single size gives a second upper bound. For
every $k\ge1$ Ji constructs a balanced Boolean function $f$ with
$\sum_{\abs S=k}\widehat f(S)^2\ge\tfrac12$ and an algorithm of revealment $2(1-2^{-k})/k$ that
determines it \cite[Lemma~2.4 and the proof of Theorem~1.2]{Ji}. At $k=\lceil2/\delta\rceil$ this
revealment is less than $\delta$, so $k(\delta)\le\lceil2/\delta\rceil$. The bound of the last
display is smaller than $2/\delta$ exactly when $\log_2(1/\delta)>3500$.

The construction of \cite[Section~4]{Liu} also gives balanced Boolean functions with at least half of
their weight on the sets of size $k$, at revealment $2(1-2^{-k})/k$.

For the supremum of the weight on the degrees $1$ to $k$ of a balanced Boolean
function that is determined by an algorithm of revealment at most $\delta$, Liu gives the lower
bound $c\min(1,k\delta\log(2k))$ with an absolute constant $c>0$, the second bound of
\cite[Theorem~1.2]{Liu}, and leaves a matching upper bound open.

The bounds above leave the order of $k(\delta)$
open, between $\delta^{-1/2}$ and $1/(\delta\log_2(1/\delta))$.

The question of Schramm and Steif quoted in the Introduction asks for the ``sharp form'' of \eqref{eq:SS}, a
bound for the sets of a single size \cite[Section~10, question~5]{SS}. For these sets Ji
\cite[Theorem~1.2]{Ji} and Liu \cite[Theorem~1.2]{Liu} give the answer up to a constant factor. The
order of $k(\delta)$ is one form of the corresponding question for the sets of size $1$ to $k$.

\section*{Data availability}

The proofs of this paper use no computation. Two Python programs accompany it. The first tests the
identities and inequalities of Sections~\ref{sec:real} to~\ref{sec:upper} on small cases and
recomputes the printed constants; its arithmetic is exact, in rational numbers, except where its
output says that it uses floating point or decimals with $50$ digits. The second reads, in the source of this paper, the paper's own numbers of
two or more digits and checks the arithmetic that links
them. Both are ancillary files of this paper, in the folder \texttt{anc} of its source; the comment
at the head of each file gives the command that runs it.

\end{document}